\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalize,nameinlink]{cleveref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{mainthm}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{example}{Example}{Examples}

\newcommand{\A}{\mathcal{A}}
\newcommand{\Perm}{\mathcal{P}}
\newcommand{\Is}{\mathcal{A}_{\mathrm{Is}}}
\newcommand{\N}{\mathcal{N}}
\newcommand{\Next}{\widehat{\mathcal{N}}}
\newcommand{\Bnet}{\mathcal{B}}
\newcommand{\Hh}{\mathcal{H}}
\newcommand{\Cat}{\mathscr{C}}
\newcommand{\Rat}{\mathscr{R}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Mob}{\widetilde{\mathrm{M\ddot ob}}}
\newcommand{\Dg}{\mathcal{D}}
\newcommand{\FS}{\nu_2}
\newcommand{\cJ}{\mathfrak{J}}
\newcommand{\refl}{\mathfrak{r}}
\newcommand{\vac}{\Omega}
\newcommand{\ctop}{c_{\mathrm{top}}}
\renewcommand{\Re}{\operatorname{Re}}
\newcommand{\Om}{\mathbf{1}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\dg}[1]{\operatorname{dg}(#1)}
\newcommand{\Lhalf}[1]{L(\tfrac12,#1)}
\newcommand{\WI}{\widetilde W}
\newcommand{\MI}{\widetilde M}

\begin{document}

\title[The central charge modulo eight and holomorphic nets]{The central charge of completely rational conformal nets modulo eight, and holomorphic conformal nets of central charge $8$ and $16$}
\author{}


\begin{abstract}
Let $\A$ be an irreducible completely rational conformal net with central charge $c$ and representation category $\Cat=\Rep(\A)$. We prove that
\[
e^{2\pi i c/8}=\frac{1}{\sqrt{\dim\Cat}}\sum_{i\in\Irr(\Cat)}d_i^2\theta_i .
\]
The proof considers the lowest twisted sector $\tau$ of the two-cycle permutation orbifold $(\A\otimes\A)^{\ZZ_2}$. The fusion rules of Kac, Longo and Xu show that $\tau$ is self-dual and, together with the Ng--Schauenburg formula, that its second Frobenius--Schur indicator equals the real part of $e^{-2\pi ic/8}$ times the normalized Gauss sum of $\Cat$. Gui's categorical PCT theorem provides an antiunitary on the sector $\tau$ which commutes with the conformal Hamiltonian and whose square is this indicator; since the lowest energy space of $\tau$ is one-dimensional, the indicator equals $+1$. In particular the central charge of every holomorphic conformal net is divisible by $8$.

We then classify holomorphic conformal nets of central charge $8$ and $16$, hence all holomorphic nets with $c<24$: they are the lattice nets of $E_8$, of $E_8\oplus E_8$ and of $D_{16}^+$. The proof works with the unitary vertex operator algebra $V_\A$ of Henriques and Tener. A bosonic simple current of weight one built from $\tau$ and, when $c=8$, the Ising fermion, yields an index-two extension containing a $\mathfrak u(1)$ current $j$. Computing the norm of $j_{(-1)}j$ in two ways gives $\dim(V_\A)_1=31c$, and positivity of affine levels then identifies $V_\A$. Rationality and $C_2$-cofiniteness of $V_\A$, as well as the modular invariance of its character, are consequences of the classification.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The central charge modulo eight}
Let $\Cat$ be a unitary modular tensor category with simple objects $i\in\Irr(\Cat)$, quantum dimensions $d_i>0$, twists $\theta_i$ and global dimension $\Dg^2=\sum_id_i^2$. Its normalized Gauss sum
\[
\xi(\Cat)=\frac1\Dg\sum_{i\in\Irr(\Cat)}d_i^2\theta_i
\]
is a root of unity, and the topological central charge $\ctop(\Cat)\in\mathbb Q/8\ZZ$ is defined by $\xi(\Cat)=e^{2\pi i\ctop/8}$. For a chiral conformal field theory with chiral algebra of central charge $c$ and representation category $\Cat$, one expects
\begin{equation}\label{eq:intro-mod8}
e^{2\pi ic/8}=\xi(\Cat),\qquad\text{that is,}\qquad c\equiv\ctop(\Cat)\pmod 8 .
\end{equation}
For a rational and $C_2$-cofinite vertex operator algebra of CFT type this follows from Zhu's modular invariance theorem \cite{Zhu96} together with Huang's theorem that the module category is modular and that the categorical and analytic modular transformations agree \cite{Hua08}: the characters carry a representation of $\mathrm{SL}_2(\ZZ)$ in which $T=e^{-2\pi ic/24}\operatorname{diag}(\theta_i)$ and $S$ is the categorical $S$-matrix, while the categorical relation $(S\operatorname{diag}(\theta_i))^3=\xi(\Cat)S^2$ holds in every modular category; comparing $(ST)^3=S^2$ with it gives \eqref{eq:intro-mod8}. In particular the central charge of a holomorphic, rational, $C_2$-cofinite vertex operator algebra is divisible by $8$.

Conformal nets \cite{GF93,KLM01} provide the operator-algebraic formulation of chiral conformal field theory. Kawahigashi, Longo and M\"uger proved that the representation category $\Rep(\A)$ of a completely rational conformal net $\A$ is a unitary modular tensor category \cite{KLM01}. No modular invariance property of characters is available in this framework, and \eqref{eq:intro-mod8} has remained open. Kac, Longo and Xu proved the congruence modulo $4$ \cite[Lemma~9.7]{KLX05}, using the solitons of the two-cycle permutation orbifold introduced by Longo and Xu \cite{LX04}; for holomorphic nets this gives $c\in4\ZZ$, and divisibility by $8$ was stated as a conjecture in \cite[Sect.~2.2]{Bis20}; see also \cite{Kaw15}.

Our first result establishes \eqref{eq:intro-mod8} for all completely rational conformal nets.

\begin{mainthm}\label{thm:A}
Let $\A$ be an irreducible completely rational conformal net with central charge $c$. Then
\[
e^{2\pi ic/8}=\xi(\Rep(\A)).
\]
In particular, if $\A$ is holomorphic, then $c\in8\ZZ$.
\end{mainthm}

The proof has two independent parts. Let $\Perm=(\A\otimes\A)^{\ZZ_2}$ be the permutation orbifold for the flip, and let $\tau$ be the irreducible twisted sector containing the vacuum vector of the Longo--Xu covering representation. Using the fusion rules of $\Rep(\Perm)$ obtained in \cite{KLX05} and the formula of Ng and Schauenburg for Frobenius--Schur indicators in modular categories \cite{NS07b}, we show in \cref{sec:orbifold} that $\tau$ is self-dual and that
\begin{equation}\label{eq:intro-indicator}
\FS(\tau)=\Re\bigl(e^{-2\pi ic/8}\,\xi(\Rep(\A))\bigr).
\end{equation}
Since $\FS(\tau)\in\{\pm1\}$ and both factors have modulus one, this already recovers the congruence modulo four. The second part is an analytic statement about self-dual sectors (\cref{sec:pct}): Gui's categorical Bisognano--Wichmann theorem \cite{Gui21} provides, on every irreducible self-dual sector $Y$, an antiunitary operator commuting with the conformal Hamiltonian whose square is $\FS(Y)$. When $\FS(Y)=-1$ this antiunitary is a quaternionic structure on each eigenspace of $L_0$, so every eigenspace has even dimension. The lowest energy space of $\tau$ is spanned by the vacuum vector of $\A$, hence $\FS(\tau)=+1$, and \eqref{eq:intro-indicator} yields \cref{thm:A}.

\subsection{Holomorphic nets of central charge $8$ and $16$}
Positive-definite even unimodular lattices exist precisely in ranks divisible by eight. In rank eight there is exactly one, the root lattice $E_8$; in rank sixteen there are exactly two, $E_8\oplus E_8$ and the even unimodular overlattice $D_{16}^+$ of the root lattice $D_{16}$ \cite{CS99}. The lattice vertex operator algebra $V_L$ of a positive-definite even lattice $L$ is rational and $C_2$-cofinite of central charge $\rank L$, and it is holomorphic exactly when $L$ is unimodular \cite{Don93,DLM97}. Dong and Mason proved that a holomorphic rational $C_2$-cofinite vertex operator algebra of CFT type and central charge $8$ (resp.\ $16$) is isomorphic to $V_{E_8}$ (resp.\ to $V_{E_8\oplus E_8}$ or $V_{D_{16}^+}$) \cite{DM04a}. Their argument starts from the modular invariance of the character, which for $c\in\{8,16\}$ determines $\dim V_1$.

Lattice conformal nets \cite{KL06,DX06} give holomorphic conformal nets for every even unimodular lattice. Henriques and Tener proved that every conformal net $\A$ has an associated unitary vertex operator algebra $V_\A$ on the finite-energy vectors of the vacuum sector, from which $\A$ can be recovered \cite{HT25}; see also \cite{CKLW18} for the converse construction. Rationality and $C_2$-cofiniteness of $V_\A$ are not known in general, so the approach of \cite{DM04a} does not apply to holomorphic nets. Combining \cref{thm:A} with a weight-two computation, we obtain:

\begin{mainthm}\label{thm:nets}
Let $\A$ be a holomorphic conformal net with central charge $c<24$ and $\Hh_\A\ne\CC\vac$. Then $c\in\{8,16\}$, and
\[
\A\cong\A_{E_8}\quad (c=8),\qquad \A\cong\A_{E_8\oplus E_8}\ \text{ or }\ \A\cong\A_{D_{16}^+}\quad (c=16).
\]
Moreover $V_\A$ is the corresponding lattice vertex operator algebra; in particular it is rational, $C_2$-cofinite and holomorphic.
\end{mainthm}

The weight-two computation is a statement about unitary vertex operator algebras. Let $V$ be a simple unitary vertex operator algebra of CFT type with central charge $c$ and finite-dimensional homogeneous subspaces, let $W=(V\otimes V)^{\sigma}$ be its permutation orbifold, and let $T^0$ be the component of the Barron--Dong--Mason twisted module \cite{BDM02} whose lowest weight space is spanned by the vacuum vector; its lowest weight is $c/16$. For $c\in\{8,16\}$ put $\delta=2-c/8$, and let $\Lhalf0$ and $\Lhalf{\frac12}$ denote the Ising vertex operator algebra and its module of lowest weight $\frac12$. Then $T^0\otimes\Lhalf{\frac12}^{\otimes\delta}$ is a module over $W\otimes\Lhalf0^{\otimes\delta}$ with one-dimensional lowest weight space of weight $1$. An \emph{admissible extension} of $V$ (\cref{def:admissible}) is a unitary $\ZZ_2$-graded extension of $W\otimes\Lhalf0^{\otimes\delta}$ by this module.

\begin{mainthm}\label{thm:voa}
Let $V$ be a simple unitary vertex operator algebra of CFT type with finite-dimensional homogeneous subspaces and central charge $c\in\{8,16\}$, and suppose that $V$ admits an admissible extension. Then $\dim V_1=31c$ and $V\cong V_L$, where $L\cong E_8$ if $c=8$, and $L$ is isomorphic to one of $E_8\oplus E_8$, $D_{16}^+$, $D_{16}$ if $c=16$.
\end{mainthm}

The odd part of an admissible extension contains a unique, up to a phase, unit vector $j$ of weight one, and $j$ generates a Heisenberg algebra. The vector $j_{(-1)}j$ has norm $\sqrt2$; its component in the weight-two space of $W$ is determined by the zero modes of $W$ on the lowest weight vector of the twisted module, and its norm turns out to be $\sqrt{(c+\dim V_1)/256}$. Comparing the two values gives $\dim V_1=31c$. Positivity of affine levels and of the Sugawara coset then identifies $V$. The analytic input needed for \cref{thm:nets} is that weight-two primary fields have vanishing one-point functions in the lowest vector of $\tau$; we prove this directly in the covering representation of Longo and Xu, through a covariance property of smeared primary fields under a local square-root coordinate change. Both \cref{thm:voa} and the net-theoretic part of \cref{thm:nets} are instances of a single criterion, \cref{thm:R}.

\subsection{Organization}
\Cref{sec:prelim-nets} collects conventions on conformal nets, modular tensor categories and Frobenius--Schur indicators. \Cref{sec:pct} relates the second indicator of a self-dual sector to categorical PCT symmetry. \Cref{sec:orbifold} computes the indicator of the twisted vacuum sector of the permutation orbifold and proves \cref{thm:A}. \Cref{sec:voa} contains the vertex-algebraic preliminaries, \cref{sec:riesz} the dimension criterion, and \cref{sec:lattice} the recognition of the lattice vertex operator algebras and the proof of \cref{thm:voa}. \Cref{sec:nets} proves \cref{thm:nets}, and \cref{sec:remarks} contains a consistency check for lattice vertex operator algebras and remarks on central charge $24$.

\section{Conformal nets, modular categories and indicators}\label{sec:prelim-nets}

\subsection{Conformal nets}\label{subsec:nets}
A \emph{conformal net} $\A$ on $S^1$ assigns to each open proper interval $I\subset S^1$ a von Neumann algebra $\A(I)$ on a Hilbert space $\Hh_\A$, subject to isotony, locality, covariance under a strongly continuous projective unitary positive-energy representation $U$ of $\mathrm{Diff}^+(S^1)$ which is a true representation on the M\"obius subgroup, and the existence of a unique, up to phase, M\"obius-invariant unit vector $\vac$, which is cyclic for $\bigvee_I\A(I)$ \cite{GF93,KLM01,CKLW18}. We assume throughout that nets are irreducible in this sense. The conformal Hamiltonian $L_0$ is the generator of rotations, and the central charge $c$ of $\A$ is that of the Virasoro subnet. We write $\Mob$ for the universal covering group of the M\"obius group $\mathrm{PSU}(1,1)$, and $R_t\in\Mob$ for the lift of the rotation by the angle $t\in\RR$. If $\Hh_\A\neq\CC\vac$ then $c>0$: for $c=0$ the only unitary positive-energy representation of the Virasoro algebra is trivial, so $L_0=0$, and uniqueness of the vacuum gives $\Hh_\A=\CC\vac$.

A representation $\pi=(\pi_I)_I$ of $\A$ is \emph{M\"obius covariant} if there is a strongly continuous unitary representation $U_\pi$ of $\Mob$ with $U_\pi(g)\pi_I(Z)U_\pi(g)^*=\pi_{gI}(U(g)ZU(g)^*)$ for $Z\in\A(I)$ and positive generator $L_0^\pi$ of $U_\pi(R_t)$. If $\pi$ is irreducible, $U_\pi$ is unique: two such representations differ by a continuous character of $\Mob$, and every such character is trivial, because $\Mob$ is connected and its Lie algebra $\mathfrak{sl}_2(\RR)$ is perfect. The superselection sectors (DHR sectors) of $\A$, their statistical dimensions $d(\pi)$, and the unitary braided tensor category $\Rep(\A)$ they form are as in \cite{GF93,KLM01}. Irreducible sectors of finite statistical dimension are M\"obius covariant with positive energy, and the conformal spin-statistics theorem identifies the univalence of such a sector $\pi$ with $e^{2\pi ih_\pi}$, where $h_\pi$ is the lowest eigenvalue of $L_0^\pi$ \cite{GL96}.

A conformal net is \emph{completely rational} if it is split, strongly additive and has finite $\mu$-index $\mu(\A)$ \cite{KLM01}. In this case $\A$ has finitely many irreducible sectors, all of finite statistical dimension, $\mu(\A)=\sum_\pi d(\pi)^2$, and $\Rep(\A)$ is a unitary modular tensor category \cite{KLM01}. A completely rational net is \emph{holomorphic} if $\mu(\A)=1$, that is, if every representation is a multiple of the vacuum representation. Tensor products and finite-group orbifolds of completely rational nets are completely rational, with $\mu(\A_1\otimes\A_2)=\mu(\A_1)\mu(\A_2)$ and $\mu(\A^G)=|G|^2\mu(\A)$ for a finite group $G$ acting properly \cite{KLM01,Xu00}.

\subsection{Modular tensor categories}\label{subsec:mtc}
Let $\Cat$ be a unitary modular tensor category with its canonical spherical structure, for which all quantum dimensions are positive. For $\Cat=\Rep(\A)$ the quantum dimension of a sector is its statistical dimension, and the twist of an irreducible sector $i$ is $\theta_i=e^{2\pi ih_i}$ \cite{GL96,KLM01}. We write $\Irr(\Cat)$ for a set of representatives of the simple objects, $0$ for the unit object, $\bar i$ for the dual of $i$, $N_{ij}^k=\dim\Hom(i\otimes j,k)$, and
\[
\Dg=\Bigl(\sum_{i}d_i^2\Bigr)^{1/2},\qquad
\xi(\Cat)=\frac1\Dg\sum_id_i^2\theta_i,\qquad \kappa=e^{2\pi ic/8}
\]
when $\Cat=\Rep(\A)$ and $c$ is the central charge of $\A$. Recall $d_{\bar i}=d_i$, $\theta_{\bar i}=\theta_i$, $N_{ij}^k=N_{ji}^k=N_{\bar i k}^{j}$, and $\sum_jN_{\bar i j}^kd_j=d_id_k$.

The unitary $S$-matrix is
\begin{equation}\label{eq:S}
S_{ij}=\frac1\Dg\sum_kN_{ij}^k\,d_k\,\frac{\theta_k}{\theta_i\theta_j},
\end{equation}
that is, $\Dg S_{ij}$ is the trace of the monodromy $c_{j,i}c_{i,j}$ on $i\otimes j$, by the balancing identity $c_{j,i}c_{i,j}=\theta_{i\otimes j}(\theta_i^{-1}\otimes\theta_j^{-1})$. The matrix $S$ is symmetric and unitary and satisfies $S^2=C$, where $C_{ij}=\delta_{i,\bar j}$ \cite{BK01,EGNO15,KLM01}. Since $S$ is symmetric, $S^{-1}=S^*=\overline S$, and since $S^2=C$, $S^{-1}=CS$; hence
\begin{equation}\label{eq:Sbar}
\overline{S_{ij}}=S_{\bar i j}.
\end{equation}
Moreover $|\xi(\Cat)|=1$ \cite{BK01,EGNO15}.

\begin{lemma}\label{lem:gauss-row}
For every $i\in\Irr(\Cat)$,
\[
\sum_{j}\overline{S_{ij}}\,d_j\theta_j=\xi(\Cat)\,d_i\,\theta_i^{-1}.
\]
\end{lemma}

\begin{proof}
By \eqref{eq:Sbar} and \eqref{eq:S},
\[
\sum_j\overline{S_{ij}}\,d_j\theta_j=\sum_jS_{\bar ij}\,d_j\theta_j
=\frac1\Dg\,\theta_i^{-1}\sum_k d_k\theta_k\sum_jN_{\bar ij}^k d_j
=\frac1\Dg\,\theta_i^{-1}\sum_k d_k^2\theta_k\,d_i,
\]
using $\theta_{\bar i}=\theta_i$ and $\sum_jN_{\bar ij}^kd_j=d_id_k$.
\end{proof}

\subsection{The second Frobenius--Schur indicator}\label{subsec:FS}
Let $\Cat$ be a rigid $C^*$-tensor category with simple unit. For each object $Y$ choose a dual $\bar Y$ together with a \emph{standard} solution of the conjugate equations \cite{LR97}, normalized so that the dual of $\bar Y$ is $Y$ with the adjoint solution. The induced pivotal structure is spherical, its dimensions are the intrinsic dimensions of \cite{LR97}, and for a unitary modular tensor category it is the canonical spherical structure used in \cref{subsec:mtc}. With respect to these data every morphism $G\colon Y_1\to Y_2$ has a transpose $G^\vee\colon\bar Y_2\to\bar Y_1$ and a conjugate
\[
\overline G=(G^\vee)^*=(G^*)^\vee\colon\bar Y_1\to\bar Y_2 .
\]

Let $Y$ be simple and self-dual, and let $u\colon Y\to\bar Y$ be unitary. Its transpose $u^\vee$ is a morphism $\bar{\bar Y}=Y\to\bar Y$, so $u^\vee=\nu\,u$ for a scalar $\nu$, which does not depend on the choice of $u$ because $\Hom(Y,\bar Y)$ is one-dimensional. This scalar is the second Frobenius--Schur indicator $\FS(Y)$, and $\FS(Y)\in\{1,-1\}$ \cite{FGSV99,NS07a}. For the representation category of a compact group, $u$ corresponds to a nondegenerate invariant bilinear form, and $\FS(Y)=1$ or $-1$ according as this form is symmetric or antisymmetric. For a simple object $Y$ which is not self-dual, $\FS(Y)=0$. In a modular tensor category the indicators are determined by the modular data:

\begin{theorem}[{\cite[Thm.~7.5]{NS07b}}]\label{thm:NS}
For every simple object $Y$ of a modular tensor category $\Rat$,
\[
\FS(Y)=\frac1{\dim\Rat}\sum_{a,b\in\Irr(\Rat)}N_{ab}^{Y}\,d_ad_b\Bigl(\frac{\theta_a}{\theta_b}\Bigr)^{2}.
\]
\end{theorem}

For $n=2$ this formula was first obtained by Bantay in rational conformal field theory \cite{Ban97}.

\section{Self-dual sectors and PCT symmetry}\label{sec:pct}

Let $\Bnet$ be an irreducible M\"obius covariant net and let $\refl(z)=\bar z$ be the reflection of $S^1$. Conjugation by $\refl$ is an automorphism of the M\"obius group which lifts to an automorphism $g\mapsto\refl g\refl$ of $\Mob$, and $\refl R_t\refl=R_{-t}$. Gui \cite{Gui21} associated to the braided $C^*$-tensor category $\Rep^{\mathrm d}(\Bnet)$ of dualized M\"obius covariant representations of finite statistical dimension a rigid categorical extension, and proved a categorical Bisognano--Wichmann theorem. In that setting every object $Y$ comes with a dual $\bar Y$ and standard evaluations, as in \cref{subsec:FS}, and the categorical modular conjugation of the upper half circle restricts to antiunitary operators
\[
\cJ_Y\colon\Hh_Y\longrightarrow\Hh_{\bar Y}
\]
with the following properties.
\begin{enumerate}[label=\textup{(J\arabic*)}]
\item\label{J1} $\cJ_{\bar Y}\cJ_Y=1_{\Hh_Y}$ \cite[Prop.~5.18]{Gui21}.
\item\label{J2} For every morphism $G\colon Y_1\to Y_2$ one has $\cJ_{Y_2}G=\overline G\,\cJ_{Y_1}$ \cite[Prop.~5.16]{Gui21}.
\item\label{J3} $\cJ_YU_Y(g)\cJ_Y^{*}=U_{\bar Y}(\refl g\refl)$ for all $g\in\Mob$ \cite[Thm.~0.1 and Thm.~6.4]{Gui21}.
\end{enumerate}
Property \ref{J3} states that $\Theta=\cJ$ is a PCT operator for the categorical extension; on the vacuum sector it is the PCT operator of $\Bnet$ given by the Bisognano--Wichmann theorem. The category $\Rep^{\mathrm d}(\Bnet)$ is a model of the braided $C^*$-tensor category of DHR sectors of $\Bnet$ of finite statistical dimension (see \cite[Sect.~1 and App.~A]{Gui21} and the references there), and the standard evaluations induce the spherical structure of \cref{subsec:FS}. In particular, $\FS(Y)$ computed in $\Rep^{\mathrm d}(\Bnet)$ is the second Frobenius--Schur indicator of the corresponding DHR sector.

\begin{proposition}\label{prop:pct}
Let $Y$ be an irreducible M\"obius covariant representation of $\Bnet$ of finite statistical dimension with $Y\cong\bar Y$, and let $u\colon\Hh_Y\to\Hh_{\bar Y}$ be a unitary intertwiner. Then $K=u^*\cJ_Y$ is an antiunitary operator on $\Hh_Y$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $K^2=\FS(Y)$;
\item $KU_Y(g)K^{*}=U_Y(\refl g\refl)$ for all $g\in\Mob$;
\item $KL_0^YK^{*}=L_0^Y$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Apply \ref{J2} to $G=u^*\colon\bar Y\to Y$: $\cJ_Yu^*=\overline{u^*}\,\cJ_{\bar Y}$. Since $\overline{u^*}=(u^{**})^\vee=u^\vee=\FS(Y)u$, property \ref{J1} gives
\[
K^2=u^*\cJ_Yu^*\cJ_Y=u^*\,\overline{u^*}\,\cJ_{\bar Y}\cJ_Y=\FS(Y)\,u^*u=\FS(Y).
\]
(ii) The operators $g\mapsto u^*U_{\bar Y}(g)u$ form a strongly continuous unitary representation of $\Mob$ implementing the covariance of $Y$, hence equal $U_Y$ by uniqueness (\cref{subsec:nets}). With \ref{J3},
\[
KU_Y(g)K^*=u^*\cJ_YU_Y(g)\cJ_Y^*u=u^*U_{\bar Y}(\refl g\refl)u=U_Y(\refl g\refl).
\]
(iii) By (ii), $Ke^{itL_0^Y}K^*=U_Y(\refl R_t\refl)=e^{-itL_0^Y}$ for $t\in\RR$. Since $K$ is antilinear, $Ke^{itL_0^Y}K^*=e^{-it\,KL_0^YK^*}$, where $KL_0^YK^*$ is self-adjoint. Two self-adjoint operators generating the same one-parameter unitary group coincide, so $KL_0^YK^*=L_0^Y$.
\end{proof}

\begin{corollary}\label{cor:odd}
Let $Y$ be as in \cref{prop:pct}. If $\FS(Y)=-1$, every eigenspace of $L_0^Y$ of finite dimension has even dimension. Equivalently, if some eigenspace of $L_0^Y$ has finite odd dimension, then $\FS(Y)=1$.
\end{corollary}

\begin{proof}
By \cref{prop:pct}(iii), $K$ leaves each eigenspace $E$ of $L_0^Y$ invariant. Suppose $K^2=-1$ and $0\ne v\in E$. Since $K$ is antiunitary, $\ip{Kx}{Ky}=\ip yx$; with $x=Kv$ and $y=v$ this gives $\ip{v}{Kv}=\ip{K^2v}{Kv}=-\ip{v}{Kv}$, so $Kv\perp v$. The subspace $\mathrm{span}\{v,Kv\}$ is two-dimensional and $K$-invariant, and so is its orthogonal complement in $E$, because $K$ is antiunitary and $K^{-1}=-K$. Induction on $\dim E$ shows that $\dim E$ is even.
\end{proof}

\begin{remark}\label{rem:voa-analogue}
For a simple self-dual module $M$ of a rational $C_2$-cofinite vertex operator algebra, the invariant bilinear form on $M$ is symmetric or antisymmetric, and its restriction to the lowest weight space is nondegenerate; \cref{cor:odd} is the operator-algebraic counterpart of the resulting parity constraint. For example, the sector of lowest weight $\frac14$ of the $\mathfrak{su}(2)$ loop group net at level one has $\FS=-1$, and all its energy eigenspaces have even dimension.
\end{remark}

\section{The twisted vacuum sector of the permutation orbifold}\label{sec:orbifold}

\subsection{The permutation orbifold}\label{subsec:perm}
Let $\A$ be a completely rational conformal net with central charge $c$, let $\Cat=\Rep(\A)$, and use the notation of \cref{subsec:mtc}; in particular $h_k$ denotes the lowest conformal weight of the irreducible sector $k\in\Irr(\Cat)$, so that $\theta_k=e^{2\pi ih_k}$. Let $\sigma$ be the flip automorphism of $\A\otimes\A$ and
\[
\Perm=(\A\otimes\A)^{\ZZ_2},\qquad \Rat=\Rep(\Perm).
\]
Longo and Xu \cite{LX04} constructed, by transporting $\A$ along the two-sheeted covering $w\mapsto w^2$ of the circle, a soliton of $\A\otimes\A$ on $\Hh_\A$, and more generally one on the space $\Hh_k$ of every irreducible sector $k$; their restrictions to $\Perm$ are the twisted sectors. Explicitly, if $I$ is a proper interval and $h_\pm\in\mathrm{Diff}^+(S^1)$ agree on a neighbourhood of $\bar I$ with the two branches of $z\mapsto z^{1/2}$, the covering representation $\pi^{\mathrm{cov}}$ of $\Perm$ on $\Hh_\A$ is
\begin{equation}\label{eq:LX-cover}
\pi^{\mathrm{cov}}_I(Z_1\otimes Z_2)=U(h_+)Z_1U(h_+)^*\,U(h_-)Z_2U(h_-)^*,\qquad Z_1,Z_2\in\A(I),
\end{equation}
extended to $\Perm(I)\subset\A(I)\,\bar\otimes\,\A(I)$; see \cite[Sect.~4]{LX04}. On $\Perm(I)$ the right-hand side does not depend on which branch is labelled $+$. The conformal Hamiltonian of $\pi^{\mathrm{cov}}$ is \cite[Cor.~4.6 and Thm.~6.3]{LX04}
\begin{equation}\label{eq:cov-L0}
L_0^{\mathrm{cov}}=\tfrac12L_0+\tfrac{c}{16}.
\end{equation}
The operator $e^{2\pi iL_0^{\mathrm{cov}}}=e^{\pi ic/8}e^{\pi iL_0}$ commutes with $\pi^{\mathrm{cov}}(\Perm)$, so the subspaces of $\Hh_\A$ on which $L_0$ is even, respectively odd, are subrepresentations.

\begin{proposition}[\cite{LX04,KLX05}]\label{prop:orbifold}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The net $\Perm$ is completely rational with $\dim\Rat=\mu(\Perm)=4\Dg^4$. Its irreducible sectors are $\lambda_i^{\pm}$ for $i\in\Irr(\Cat)$, $\lambda_{ij}$ for unordered pairs $\{i,j\}$ of distinct elements of $\Irr(\Cat)$, and $\tau_k^\pm$ for $k\in\Irr(\Cat)$, with the following dimensions and twists:
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Sector & Restriction of & Dimension & Twist \\
\midrule
$\lambda_i^\pm$ & $i\otimes i$ & $d_i^2$ & $\theta_i^2$\\
$\lambda_{ij}$ & $i\otimes j\oplus j\otimes i$ & $2d_id_j$ & $\theta_i\theta_j$\\
$\tau_k^\pm$ & soliton of $k$ & $\Dg d_k$ & $\pm e^{2\pi ic/16}e^{\pi ih_k}$\\
\bottomrule
\end{tabular}
\end{center}
Here $\lambda_0^+$ is the vacuum sector, $\lambda_i^+\oplus\lambda_i^-$ is the restriction of $i\otimes i$, and $\tau_k^+$, $\tau_k^-$ are the restrictions of the soliton of $k$ to the subspaces of $\Hh_k$ on which $L_0-h_k$ is even, respectively odd; their lowest weights are $\frac{h_k}2+\frac c{16}$ and an element of $\frac{h_k}2+\frac c{16}+\frac12+\ZZ_{\ge0}$.
\item The sector $\tau:=\tau_0^+$ is the even part of $\pi^{\mathrm{cov}}$. Its lowest weight is $c/16$, and the corresponding eigenspace of $L_0^\tau$ is $\CC\vac$.
\item Put $\chi=\lambda_0^-$. Then $\chi\otimes\lambda_i^\pm\cong\lambda_i^\mp$, $\chi\otimes\lambda_{ij}\cong\lambda_{ij}$ and $\chi\otimes\tau_k^\pm\cong\tau_k^\mp$.
\item For all $k\in\Irr(\Cat)$ and all choices of signs $\epsilon,\epsilon'$,
\begin{equation}\label{eq:fusion}
N_{\tau_0^{\epsilon},\tau_k^{\epsilon'}}^{\lambda_i^+}+N_{\tau_0^{\epsilon},\tau_k^{\epsilon'}}^{\lambda_i^-}=N_{ii}^k,
\qquad
N_{\tau_0^{\epsilon},\tau_k^{\epsilon'}}^{\lambda_{ij}}=N_{ij}^k .
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[References]
Complete rationality and $\mu(\Perm)=|\ZZ_2|^2\mu(\A)^2$ follow from \cite{KLM01,Xu00}. The list of sectors, their dimensions and the fusion rules (iii), (iv) are obtained in \cite[Sects.~8--9]{KLX05}; the twisted sectors and their conformal weights are constructed in \cite[Sect.~6]{LX04}, and (ii) is \eqref{eq:cov-L0} together with $\ker L_0=\CC\vac$ in $\Hh_\A$. The twists of $\lambda_i^\pm$ and $\lambda_{ij}$ are $e^{2\pi i(2h_i)}$ and $e^{2\pi i(h_i+h_j)}$, since the lowest weights of these sectors lie in $2h_i+\ZZ$ and $h_i+h_j+\ZZ$; the twists of $\tau_k^\pm$ follow from the lowest weights by the spin-statistics theorem \cite{GL96}.
\end{proof}

\begin{remark}\label{rem:orbifold-check}
The dimensions in (i) are consistent with $\dim\Rat=4\Dg^4$:
$\sum_i2d_i^4+\sum_{i\neq j}2d_i^2d_j^2+2\Dg^2\sum_kd_k^2=2\Dg^4+2\Dg^4$. Likewise, (iv) is consistent with $d(\tau_0^\epsilon)d(\tau_k^{\epsilon'})=\Dg^2d_k$, because $\sum_{i,j}N_{ij}^kd_id_j=\Dg^2d_k$. For the permutation orbifolds of rational vertex operator algebras, \eqref{eq:fusion} also follows from the Verlinde formula applied to the $S$-matrix of \cite{BHS98}. Only the sums over the two signs in \eqref{eq:fusion} enter below.
\end{remark}

\begin{lemma}\label{lem:selfdual}
The sectors $\tau_0^+$ and $\tau_0^-$ are self-dual.
\end{lemma}

\begin{proof}
Let $\epsilon\in\{+,-\}$ and let $Z$ be the dual of $\tau_0^\epsilon$, the unique irreducible sector with $N_{\tau_0^\epsilon,Z}^{\lambda_0^+}=1$. Fusion respects the $\ZZ_2$-grading of $\Rat$ by twisted and untwisted sectors, so $Z$ is twisted, $Z=\tau_k^{\epsilon'}$. By \eqref{eq:fusion}, $N_{\tau_0^\epsilon,\tau_k^{\epsilon'}}^{\lambda_0^+}\le N_{00}^k=\delta_{k,0}$, so $k=0$. Duality preserves twists in a ribbon category, and $\tau_0^+$, $\tau_0^-$ have opposite twists by \cref{prop:orbifold}(i). Hence $Z=\tau_0^\epsilon$.
\end{proof}

\subsection{The indicator of the twisted vacuum sector}

\begin{theorem}\label{thm:indicator}
For both signs,
\[
\FS(\tau_0^\pm)=\Re\bigl(\kappa^{-1}\xi(\Cat)\bigr),\qquad \kappa=e^{2\pi ic/8}.
\]
\end{theorem}

\begin{proof}
Let $Y\in\{\tau_0^+,\tau_0^-\}$. By \cref{thm:NS} and $\dim\Rat=4\Dg^4$,
\[
\FS(Y)=\frac1{4\Dg^4}\sum_{a,b}N_{ab}^Yd_ad_b\Bigl(\frac{\theta_a}{\theta_b}\Bigr)^2 .
\]
Frobenius reciprocity gives $N_{ab}^Y=N_{\bar aY}^{b}$; replacing $a$ by $\bar a$ and using $d_{\bar a}=d_a$, $\theta_{\bar a}=\theta_a$,
\[
\FS(Y)=\frac1{4\Dg^4}\sum_{a,b}N_{aY}^{b}\,d_ad_b\Bigl(\frac{\theta_a}{\theta_b}\Bigr)^2 .
\]
Since $Y$ is twisted, $N_{aY}^b\neq0$ only if exactly one of $a,b$ is twisted. Let $M$ be the sum over untwisted $a$ and twisted $b$, and $M'$ the sum over twisted $a$ and untwisted $b$. By Frobenius reciprocity and \cref{lem:selfdual}, $N_{aY}^b=N_{b\bar Y}^a=N_{bY}^a$, so
\[
M'=\sum_{b\ \mathrm{untw.},\,a\ \mathrm{tw.}}N_{bY}^a\,d_ad_b\Bigl(\frac{\theta_a}{\theta_b}\Bigr)^2=\overline M,
\]
since all twists have modulus one. Hence $\FS(Y)=(M+\overline M)/(4\Dg^4)$.

For untwisted $a$ and $b=\tau_k^{\epsilon'}$ we have $N_{aY}^{b}=N_{Y,b}^{a}$ by reciprocity, self-duality of $Y$ and commutativity of fusion, and $d_b\theta_b^{-2}=\Dg d_k\kappa^{-1}\theta_k^{-1}$ for both signs $\epsilon'$. The untwisted sectors $\lambda_i^\pm$ contribute $d_a\theta_a^2=d_i^2\theta_i^4$, and $\lambda_{ij}$ contributes $2d_id_j\theta_i^2\theta_j^2$. Therefore \eqref{eq:fusion} gives
\[
M=\sum_{k,\epsilon'}\frac{\Dg d_k}{\kappa\theta_k}\Bigl[\sum_id_i^2\theta_i^4N_{ii}^k+\sum_{\{i,j\},\,i\ne j}2d_id_j\theta_i^2\theta_j^2N_{ij}^k\Bigr]
=\frac{2\Dg}{\kappa}\,F,
\qquad
F=\sum_{i,j,k}N_{ij}^k\,d_id_jd_k\,\frac{\theta_i^2\theta_j^2}{\theta_k},
\]
where we used $N_{ij}^k=N_{ji}^k$. Complex conjugation of \eqref{eq:S} gives $\Dg\overline{S_{ij}}=\sum_kN_{ij}^kd_k\theta_i\theta_j\theta_k^{-1}$, so by \cref{lem:gauss-row}
\[
F=\Dg\sum_{i}d_i\theta_i\sum_jd_j\theta_j\overline{S_{ij}}=\Dg\,\xi(\Cat)\sum_id_i^2=\Dg^3\xi(\Cat).
\]
Consequently $M=2\Dg^4\kappa^{-1}\xi(\Cat)$ and
\[
\FS(Y)=\frac{M+\overline M}{4\Dg^4}=\frac12\Bigl(\kappa^{-1}\xi(\Cat)+\overline{\kappa^{-1}\xi(\Cat)}\Bigr)=\Re\bigl(\kappa^{-1}\xi(\Cat)\bigr).\qedhere
\]
\end{proof}

\begin{corollary}[{cf.\ \cite[Lemma~9.7]{KLX05}}]\label{cor:mod4}
$\kappa^{-1}\xi(\Cat)\in\{1,-1\}$; equivalently $c\equiv\ctop(\Cat)\pmod 4$.
\end{corollary}

\begin{proof}
By \cref{lem:selfdual}, $\FS(\tau)\in\{\pm1\}$, and $|\kappa^{-1}\xi(\Cat)|=1$. A complex number of modulus one with real part $\pm1$ equals $\pm1$.
\end{proof}

\subsection{Proof of \cref{thm:A}}
By \cref{prop:orbifold}(ii) the eigenspace of $L_0^\tau$ for the eigenvalue $c/16$ is one-dimensional, and $\tau$ is self-dual by \cref{lem:selfdual}. The net $\Perm$ is M\"obius covariant and $\tau$ has finite statistical dimension, so \cref{cor:odd} applies and gives $\FS(\tau)=1$. By \cref{thm:indicator}, $\Re(\kappa^{-1}\xi(\Cat))=1$, and since $|\kappa^{-1}\xi(\Cat)|=1$, we obtain $\xi(\Cat)=\kappa=e^{2\pi ic/8}$. If $\A$ is holomorphic, $\Cat$ is the category of Hilbert spaces, $\xi(\Cat)=1$, and $c\in8\ZZ$. \qed

\begin{remark}\label{rem:examples}
(1) For the Ising net, $c=\frac12$, the sectors have dimensions $1,\sqrt2,1$ and conformal weights $0,\frac1{16},\frac12$ \cite{KL04}, and $\xi=\frac12(1+2e^{\pi i/8}-1)=e^{\pi i/8}=\kappa$.

(2) The sector $\tau_0^-$ has the same indicator as $\tau_0^+$, but its eigenspaces need not have odd dimension: the lowest one is the lowest odd-energy subspace of $\Hh_\A$. The argument uses the specific component $\tau_0^+$ containing the vacuum vector.

(3) For a holomorphic net, \cref{prop:orbifold} and \cref{thm:A} show that $\Rat$ is pointed with fusion group $\ZZ_2\times\ZZ_2$ and twists $1,1,\theta_\tau,-\theta_\tau$ with $\theta_\tau=e^{2\pi ic/16}=(-1)^{c/8}$. If $c\equiv4\pmod 8$ were possible, $\Rat$ would be equivalent to the product of the semion and anti-semion categories, in which the twisted sectors have indicator $-1$; \cref{cor:odd} excludes this. In particular the standing assumption $c\in8\ZZ$ of \cite[Sect.~2.2]{Bis20} holds for every holomorphic net.
\end{remark}

\section{Unitary vertex operator algebras and the permutation-twisted module}\label{sec:voa}

\subsection{Conventions}
We follow \cite{FHL93,LL04,Kac98} for vertex operator algebras and \cite{CKLW18} for unitarity. A vertex operator algebra is $V=\bigoplus_{n\in\ZZ}V_n$ with vacuum $\Om$, conformal vector $\omega$ and vertex operators $Y(a,z)=\sum_{n\in\ZZ}a_{(n)}z^{-n-1}$; we write $L_n=\omega_{(n+1)}$, and for homogeneous $a$ we put $a_n=a_{(n+\wt a-1)}$, so that $a_nV_m\subset V_{m-n}$, and $o(a)=a_0=a_{(\wt a-1)}$ for the zero mode; the same notation is used on modules. $V$ is of CFT type if $V_n=0$ for $n<0$ and $V_0=\CC\Om$. We use the commutator formula and skew-symmetry \cite{LL04},
\begin{align}
[a_{(m)},b_{(n)}]&=\sum_{i\geq0}\binom{m}{i}(a_{(i)}b)_{(m+n-i)},\label{eq:comm}\\
a_{(n)}b&=\sum_{k\geq0}(-1)^{n+k+1}\frac{L_{-1}^k}{k!}\,b_{(n+k)}a,\label{eq:skew}
\end{align}
and the identities $(L_{-1}a)_{(n)}=-n\,a_{(n-1)}$ and $\Om_{(n)}=\delta_{n,-1}$.

A unitary vertex operator algebra \cite[Sect.~5]{CKLW18} is a vertex operator algebra $V$ with an inner product $\ip\cdot\cdot$, antilinear in the first and linear in the second variable and normalized by $\norm\Om=1$, together with an antilinear automorphism $\vartheta$ such that
\begin{equation}\label{eq:invariance}
\ip{Y(\vartheta a,z)b}{c}=\ip{b}{Y(e^{\bar zL_1}(-\bar z^{-2})^{L_0}a,\bar z^{-1})c}
\end{equation}
for all $a,b,c\in V$. The operator $\vartheta$ is an involution determined by $\ip\cdot\cdot$, and every automorphism of $V$ preserving the inner product commutes with $\vartheta$ \cite[Sect.~5]{CKLW18}. From \eqref{eq:invariance} one obtains $L_n^\dagger=L_{-n}$ and, for a primary vector $a$ of weight one,
\begin{equation}\label{eq:adjoint}
(a_n)^\dagger=-(\vartheta a)_{-n}.
\end{equation}
A primary vector $a$ of weight one is \emph{Hermitian} if $\vartheta a=-a$; then $a_n^\dagger=a_{-n}$. Tensor products of unitary vertex operator algebras are unitary, and a unitary vertex operator algebra of CFT type is simple \cite[Sect.~5]{CKLW18}. For a finite group $G$ of unitary automorphisms of a simple $V$, the fixed point subalgebra $V^G$ is simple \cite{DLM96} and unitary.

\subsection{Weight one and weight two}
Let $V$ be a simple unitary vertex operator algebra of CFT type with central charge $c>0$ and finite-dimensional homogeneous subspaces.

\begin{lemma}\label{lem:wt12}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every $a\in V_1$ is primary, and $V_1^{h}=\{a\in V_1:\vartheta a=-a\}$ is a real form of $V_1$ on which $\ip\cdot\cdot$ is real and positive definite. There is a basis $x_1,\dots,x_{n}$, $n=\dim V_1$, of $V_1$ contained in $V_1^h$ with
\begin{equation}\label{eq:ONB}
\ip{x_a}{x_b}=\delta_{ab},\qquad x_{a,(1)}x_b=\delta_{ab}\Om,\qquad x_{a,m}^\dagger=x_{a,-m}.
\end{equation}
\item $V_1$ is a reductive Lie algebra under $[a,b]=a_{(0)}b$, and $\g_\RR=iV_1^h$ is a compact real form on which the invariant form $(a,b)\mapsto a_{(1)}b$ is negative definite.
\item Put $P_2=\{q\in V_2:L_1q=L_2q=0\}$. There is an orthogonal decomposition
\begin{equation}\label{eq:V2}
V_2=\CC\omega\oplus L_{-1}V_1\oplus P_2,\qquad \norm{\omega}^2=\tfrac c2 .
\end{equation}
\item For $a\in V_1$ one has $a_{1}\omega=a$. If $a\in V_1^h$ and $y\in V_2$, then $a_{2}y=\ip{L_{-1}a}{y}\Om$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $a\in V_1$, $L_na=0$ for $n\geq2$ by weight, and $L_1a=\ip{\Om}{L_1a}\Om=\ip{L_{-1}\Om}{a}\Om=0$. Since $\vartheta$ is an antilinear involution commuting with $L_0$, $V_1=V_1^h\oplus iV_1^h$. The operator $\vartheta$ is antiunitary, so $\ip{a}{b}=\overline{\ip{\vartheta a}{\vartheta b}}$, which is real for $a,b\in V_1^h$. For Hermitian $a,b$ one has, by \eqref{eq:adjoint}, $a_{(1)}b=a_1b=\ip{\Om}{a_1b}\Om=\ip{a_{-1}\Om}{b}\Om=\ip ab\Om$. An orthonormal basis of the Euclidean space $V_1^h$ therefore satisfies \eqref{eq:ONB}.

(ii) For $a,b\in\g_\RR$ one has $\vartheta a=a$, $\vartheta b=b$ and $\vartheta(a_{(0)}b)=a_{(0)}b$, so $\g_\RR$ is a real Lie subalgebra. The form $(a,b)\mapsto a_{(1)}b$ is invariant, and by the computation in (i) it satisfies $a_{(1)}a=-\norm{a}^2\Om$ on $\g_\RR$. A real Lie algebra with a negative definite invariant form is compact, so $\g_\RR$ is compact and $V_1=\g_\RR\otimes_\RR\CC$ is reductive; cf.\ \cite{DL14}.

(iii) Since $L_1L_{-1}a=2L_0a=2a$ for $a\in V_1$, the map $L_{-1}\colon V_1\to V_2$ is injective with adjoint $L_1$, so $V_2=L_{-1}V_1\oplus\ker(L_1|_{V_2})$ orthogonally. On $\ker L_1$ the map $L_2$ takes values in $V_0=\CC\Om$; it is adjoint to $\Om\mapsto L_{-2}\Om=\omega$, and $L_1\omega=0$, $L_2\omega=\tfrac c2\Om\neq0$. Hence $\ker L_1=\CC\omega\oplus P_2$ orthogonally, and $\norm{\omega}^2=\ip{\Om}{L_2L_{-2}\Om}=\tfrac c2$.

(iv) Since $a$ is primary of weight one, $[L_m,a_n]=-na_{m+n}$; hence $a_1\omega=a_1L_{-2}\Om=[a_1,L_{-2}]\Om=a_{-1}\Om=a$. For $a\in V_1^h$, $a_2y\in V_0$ and $\ip{\Om}{a_2y}=\ip{a_{-2}\Om}{y}=\ip{L_{-1}a}{y}$, using $a_2^\dagger=a_{-2}$ and $a_{-2}\Om=a_{(-2)}\Om=L_{-1}a$.
\end{proof}

Let $\sigma$ be the flip of $V\otimes V$ and $W=(V\otimes V)^\sigma$. For $y\in V$ we write $\dg y=y\otimes\Om+\Om\otimes y\in W$. The weight-two space of $W$ decomposes orthogonally as
\begin{equation}\label{eq:W2}
W_2=\dg{V_2}\oplus \operatorname{Sym}^2V_1,\qquad \operatorname{Sym}^2V_1=\Bigl\{\sum_{a,b}m_{ab}\,x_a\otimes x_b:\ m_{ab}=m_{ba}\Bigr\},
\end{equation}
$W_1=\dg{V_1}$, and the conformal vector of $W$ is $\omega_W=\dg\omega$, with $\norm{\omega_W}^2=c$.

\subsection{The permutation-twisted module}\label{subsec:BDM}
Let $V$ be any vertex operator algebra of central charge $c$. Barron, Dong and Mason \cite{BDM02} constructed, for every $V$-module, a $\sigma$-twisted $V\otimes V$-module; we use the one built on $V$ itself, denoted $T$. As a vector space $T=V$. Define
\[
\Delta_2(z)=\exp\Bigl(\sum_{l\geq1}\varrho_lz^{-l/2}L_l\Bigr)\,2^{-L_0}\,z^{-L_0/2},
\]
where the numbers $\varrho_l$ are determined by $\exp\bigl(-\sum_{l\geq1}\varrho_lt^{l+1}\tfrac{d}{dt}\bigr)t=\tfrac12(1+t)^2-\tfrac12$; in particular $\varrho_1=-\tfrac12$ and $\varrho_2=\tfrac14$. The twisted vertex operators satisfy \cite[Sect.~3]{BDM02}
\begin{equation}\label{eq:BDM}
Y_T(v\otimes\Om,z)=Y\bigl(\Delta_2(z)v,z^{1/2}\bigr)\qquad(v\in V),
\end{equation}
the operator $Y_T(\Om\otimes v,z)$ is obtained from \eqref{eq:BDM} by the substitution $z^{1/2}\mapsto -z^{1/2}$, and the twisted Virasoro operator is
\begin{equation}\label{eq:twistedL0}
L^T_0=\tfrac12L_0+\tfrac{c}{16}.
\end{equation}
This construction requires no rationality assumption on $V$ \cite{BDM02}. For $v\in V\otimes V$ with $\sigma v=v$ the operator $Y_T(v,z)$ involves only integral powers of $z$, and for $\sigma v=-v$ only powers in $\tfrac12+\ZZ$. Consequently
\[
T^0=\bigoplus_{m\geq0}V_{2m},\qquad T^1=\bigoplus_{m\geq0}V_{2m+1}
\]
are $W$-submodules of $T$, the $L_0^T$-weights of $T^0$ lie in $\tfrac c{16}+\ZZ_{\ge0}$, and the lowest weight space of $T^0$ is $V_0$. When $V$ is of CFT type, $V_0=\CC\Om$, so every zero mode $o_T(b)$, $b\in W$, acts on $\Om$ by a scalar, and we define
\[
\varphi_T\colon W_2\to\CC,\qquad o_T(b)\Om=\varphi_T(b)\Om .
\]
Let $\Om^*$ be the linear form on $V$ which is $1$ on $\Om$ and vanishes on $\bigoplus_{m>0}V_m$. Since the modes $b_m$, $m\neq0$, of $b\in W_2$ shift the $L_0^T$-weight, one has
\begin{equation}\label{eq:onepoint}
\Om^*\bigl(Y_T(b,z)\Om\bigr)=\varphi_T(b)\,z^{-2}\qquad(b\in W_2).
\end{equation}

\begin{lemma}\label{lem:BDMcoeff}
Let $V$ be of CFT type with central charge $c$. Then
\[
\varphi_T(\omega_W)=\frac{c}{16},\qquad \varphi_T(\dg{q})=0\quad\text{for every }q\in P_2 .
\]
\end{lemma}

\begin{proof}
The first identity is \eqref{eq:twistedL0} applied to $\Om$. For the second, let $q\in P_2$ and write $\dg q=v+\sigma v$ with $v=q\otimes\Om$. Since $v-\sigma v$ is $\sigma$-odd, $Y_T(v-\sigma v,z)$ contributes only powers of $z$ in $\tfrac12+\ZZ$, so the integral part of $Y_T(v,z)$ equals $\tfrac12Y_T(\dg q,z)$, and by \eqref{eq:onepoint} $\varphi_T(\dg q)$ is twice the coefficient of $z^{-2}$ in $\Om^*(Y_T(q\otimes\Om,z)\Om)$. As $q$ is primary of weight two, $\Delta_2(z)q=\tfrac14z^{-1}q$, and by \eqref{eq:BDM}
\[
\Om^*\bigl(Y_T(q\otimes\Om,z)\Om\bigr)=\tfrac14z^{-1}\,\Om^*\bigl(Y(q,z^{1/2})\Om\bigr)=\tfrac14z^{-1}\,\Om^*\bigl(e^{z^{1/2}L_{-1}}q\bigr)=0,
\]
because $e^{wL_{-1}}q\in\bigoplus_{m\geq2}V_m$.
\end{proof}

\begin{remark}\label{rem:stress}
The same computation recovers the first identity: $L_1\omega=0$ and $L_2\omega=\tfrac c2\Om$ give $\Delta_2(z)\omega=\tfrac14z^{-1}\omega+\tfrac{c}{32}z^{-2}\Om$, so the coefficient of $z^{-2}$ in $\Om^*(Y_T(\omega\otimes\Om,z)\Om)$ is $c/32$. In the same way, for $q\in P_2$ the $z^{-2}$-coefficient of $Y_T(\dg q,z)=\tfrac14z^{-1}\bigl(Y(q,z^{1/2})+Y(q,-z^{1/2})\bigr)$ is $\tfrac12o(q)$; the net-theoretic counterpart of this identity is \cref{prop:soliton-primary}.
\end{remark}

\section{Weight-one odd extensions and the dimension of $V_1$}\label{sec:riesz}

Throughout this section $V$ is a simple unitary vertex operator algebra of CFT type with finite-dimensional homogeneous subspaces and central charge $c\in\{8,16\}$, and
\[
\delta=2-\frac c8\in\{0,1\}.
\]
Let $\Lhalf0$ be the simple unitary Virasoro vertex operator algebra of central charge $\tfrac12$, with vacuum $\Om_{\mathrm{Is}}$ and conformal vector $\omega_{\mathrm{Is}}$, $\norm{\omega_{\mathrm{Is}}}^2=\tfrac14$, and let $\Lhalf{\tfrac12}$ be its irreducible module of lowest weight $\tfrac12$ \cite{FZ92}; recall $\Lhalf0_1=0$ and $\Lhalf0_2=\CC\omega_{\mathrm{Is}}$. Put
\[
\WI=W\otimes\Lhalf0^{\otimes\delta},\qquad
\MI=T^0\otimes\Lhalf{\tfrac12}^{\otimes\delta}.
\]
Then $\WI$ is a simple unitary vertex operator algebra of CFT type and $\MI$ is a $\WI$-module. When $\delta=1$ we write $b$ for $b\otimes\Om_{\mathrm{Is}}$ ($b\in W$) and $\omega_{\mathrm{Is}}$ for $\Om\otimes\omega_{\mathrm{Is}}$; thus $\omega_{\WI}=\omega_W+\delta\,\omega_{\mathrm{Is}}$.

\subsection{Weight-one odd extensions}

\begin{definition}\label{def:odd-ext}
A \emph{weight-one odd extension} of $V$ is a unitary vertex operator algebra $X$ together with a unitary automorphism $\alpha$ of $X$ with $\alpha^2=1$ such that, writing $X^\ell=\{x\in X:\alpha x=(-1)^\ell x\}$ for $\ell=0,1$:
\begin{enumerate}[label=\textup{(X\arabic*)}]
\item\label{X1} there is a unitary isomorphism of vertex operator algebras $\iota\colon \WI\to X^0$; in particular $\omega_X=\iota(\omega_{\WI})$;
\item\label{X2} $X^1_m=0$ for $m<1$, and $\dim X^1_1=1$.
\end{enumerate}
\end{definition}

We identify $X^0$ with $\WI$ via $\iota$. Since $\alpha$ is unitary, $X=X^0\oplus X^1$ orthogonally, and since $\alpha$ is an automorphism, $X^\ell_{(m)}X^{\ell'}\subset X^{\ell+\ell'\bmod 2}$.

\begin{lemma}\label{lem:basic}
Let $X$ be a weight-one odd extension of $V$. Then $X$ is of CFT type, $X^0_1=\dg{V_1}$, and
\begin{equation}\label{eq:X02}
X^0_2=W_2\oplus\delta\,\CC\,\omega_{\mathrm{Is}}
\end{equation}
orthogonally. Every zero mode $o(b)$, $b\in X^0_2$, acts on the line $X^1_1$ by a scalar $\varphi_X(b)$.
\end{lemma}

\begin{proof}
$\WI$ is of CFT type, and by \ref{X2} $X_m=\WI_m$ for $m\le0$; hence $X$ is of CFT type. The descriptions of $X^0_1$ and $X^0_2$ follow from $W_1=\dg{V_1}$, from \eqref{eq:W2}, from $\Lhalf0_1=0$, $\Lhalf0_2=\CC\omega_{\mathrm{Is}}$, and from the definition of the tensor product inner product. Zero modes of $X^0$ preserve conformal weight and parity, hence preserve the line $X^1_1$.
\end{proof}

We call $\varphi_X\colon X^0_2\to\CC$ the \emph{zero-mode functional} of $X$.

\subsection{The current of the extension}

\begin{lemma}\label{lem:current}
Let $X$ be a weight-one odd extension of $V$. There is a unit vector $j\in X^1_1$ with $\vartheta j=-j$, and for every such $j$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $j$ is primary of weight one, $j_{(0)}j=0$, $j_{(1)}j=\Om$, $j_{(m)}j=0$ for $m\ge2$, and
\[
[j_m,j_{m'}]=m\,\delta_{m+m',0},\qquad j_m^\dagger=j_{-m};
\]
\item the vector $s=j_{(-1)}j$ lies in $X^0_2$ and $\norm{s}^2=2$;
\item for every $b\in X^0_2$,
\begin{equation}\label{eq:riesz}
\ip{s}{b}=\ip{j}{o(b)j}=\varphi_X(b).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The unitary automorphism $\alpha$ commutes with $\vartheta$ \cite[Sect.~5]{CKLW18}, so $\vartheta$ preserves the line $X^1_1$. If $0\neq j_0\in X^1_1$ and $\vartheta j_0=\mu j_0$, then $|\mu|=1$, and $j=\eta j_0/\norm{j_0}$ with $\eta^2=-\mu$ satisfies $\vartheta j=\bar\eta\mu j_0/\norm{j_0}=-j$.

(i) $L_mj\in X^1_{1-m}=0$ for $m\ge1$, so $j$ is primary and $j_m^\dagger=j_{-m}$ by \eqref{eq:adjoint}. We have $j_{(1)}j\in X_0=\CC\Om$ and $\ip{\Om}{j_1j}=\ip{j_{-1}\Om}{j}=\norm{j}^2=1$, so $j_{(1)}j=\Om$, and $j_{(m)}j\in X_{1-m}=0$ for $m\geq2$. Skew-symmetry \eqref{eq:skew} gives $j_{(0)}j=-j_{(0)}j+L_{-1}(j_{(1)}j)=-j_{(0)}j$, so $j_{(0)}j=0$. The commutation relations follow from \eqref{eq:comm}.

(ii) Parity gives $s\in X^0_2$. Since $s=j_{-1}j_{-1}\Om$, (i) gives $\norm{s}^2=\ip{\Om}{j_1j_1j_{-1}j_{-1}\Om}=2$.

(iii) Using $j_{-1}^\dagger=j_1$ and skew-symmetry,
\[
\ip{s}{b}=\ip{j_{-1}j}{b}=\ip{j}{j_{(1)}b}=\Bigl\langle j,\sum_{k\ge0}(-1)^k\frac{L_{-1}^k}{k!}b_{(1+k)}j\Bigr\rangle=\ip{j}{b_{(1)}j},
\]
because $b_{(1+k)}j\in X^1_{1-k}=0$ for $k\geq1$. Since $b_{(1)}=o(b)$ for $b$ of weight two, this is $\varphi_X(b)$.
\end{proof}

\begin{lemma}\label{lem:commutant}
Let $X$ and $j$ be as in \cref{lem:current}. For every $a\in V_1$ and $m\geq0$,
\[
\dg a_{(m)}j=0,\qquad \dg a_{(m)}s=0 .
\]
\end{lemma}

\begin{proof}
For $m\geq1$, $\dg a_{(m)}j\in X^1_{1-m}=0$. By parity, $\dg a_{(0)}j\in X^1_1=\CC j$, say $\dg a_{(0)}j=\zeta j$. The operator $\dg a_{(0)}$ is a derivation of all products and annihilates $\Om$; applying it to $j_{(1)}j=\Om$ yields $0=(\dg a_{(0)}j)_{(1)}j+j_{(1)}(\dg a_{(0)}j)=2\zeta\Om$, so $\zeta=0$. Finally, by \eqref{eq:comm},
\[
\dg a_{(m)}s=\dg a_{(m)}j_{(-1)}j=\sum_{i\geq0}\binom mi(\dg a_{(i)}j)_{(m-1-i)}j+j_{(-1)}\dg a_{(m)}j=0.\qedhere
\]
\end{proof}

\subsection{The Riesz vector and the dimension criterion}
Let $X$ be a weight-one odd extension and $j$, $s$ as above. By \eqref{eq:X02} there are a unique $R\in W_2$ and, when $\delta=1$, a unique $\beta\in\CC$ with
\begin{equation}\label{eq:Rdef}
s=R+\delta\,\beta\,\omega_{\mathrm{Is}} .
\end{equation}
We call $R$ the \emph{Riesz vector} of $X$; by \eqref{eq:riesz} it represents $\varphi_X|_{W_2}$. Consider the conditions
\begin{enumerate}[label=\textup{($\Phi$\arabic*)}]
\item\label{Phi1} $\varphi_X(\omega_W)=\dfrac c{16}$, and $\varphi_X(\omega_{\mathrm{Is}})=\tfrac12$ if $\delta=1$;
\item\label{Phi2} $\varphi_X(\dg q)=0$ for every $q\in P_2$.
\end{enumerate}

\begin{theorem}\label{thm:R}
Let $X$ be a weight-one odd extension of $V$ satisfying \ref{Phi1}, and let $x_1,\dots,x_n$ be a basis of $V_1$ as in \eqref{eq:ONB}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\ip Rb=\varphi_X(b)$ for all $b\in W_2$; if $\delta=1$, then $\beta=2$.
\item $\norm R^2=\dfrac c8$.
\item There is a unique $q\in P_2$ such that
\begin{equation}\label{eq:Rgeneral}
R=\frac1{16}\Bigl(\omega_W-\sum_{a=1}^nx_a\otimes x_a\Bigr)+\dg q-\sum_{a,b=1}^{n}\ip{x_{a,-1}x_b}{q}\,x_a\otimes x_b ,
\end{equation}
and $q$ is characterized by $2\ip{q}{q'}=\varphi_X(\dg{q'})$ for all $q'\in P_2$.
\item If $X$ also satisfies \ref{Phi2}, then $q=0$,
\begin{equation}\label{eq:Rformula}
R=\frac1{16}\Bigl(\omega_W-\sum_{a=1}^nx_a\otimes x_a\Bigr),\qquad \norm R^2=\frac{c+\dim V_1}{256},
\end{equation}
and consequently $\dim V_1=31c$; that is, $\dim V_1=248$ for $c=8$ and $\dim V_1=496$ for $c=16$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) For $b\in W_2$, the vector $\omega_{\mathrm{Is}}$ is orthogonal to $b$, so \eqref{eq:riesz} gives $\ip Rb=\ip sb=\varphi_X(b)$. If $\delta=1$, then similarly $\bar\beta\norm{\omega_{\mathrm{Is}}}^2=\ip{s}{\omega_{\mathrm{Is}}}=\varphi_X(\omega_{\mathrm{Is}})=\tfrac12$, whence $\beta=2$.

(ii) By \cref{lem:current}(ii) and the orthogonality in \eqref{eq:X02}, $2=\norm s^2=\norm R^2+\delta\,|\beta|^2\norm{\omega_{\mathrm{Is}}}^2=\norm R^2+\delta$. Thus $\norm R^2=2-\delta=c/8$.

(iii) By \eqref{eq:W2} and \eqref{eq:V2} we may write uniquely
\[
R=\dg{y}+\sum_{a,b}m_{ab}\,x_a\otimes x_b,\qquad y=\rho\,\omega+L_{-1}y'+q,\quad y'\in V_1,\ q\in P_2,\quad m_{ab}=m_{ba}.
\]
By \cref{lem:commutant}, $\dg a_{(m)}s=0$ for $m\ge0$; since $\dg a_{(m)}\omega_{\mathrm{Is}}=0$ for $m\geq0$, also $\dg a_{(m)}R=0$. We evaluate this for $a=x_e$ and $m=2,1$, using \cref{lem:wt12}.

For $m=2$: $\dg{x_e}_{(2)}=x_{e,2}\otimes1+1\otimes x_{e,2}$ annihilates $V_1\otimes V_1$ and maps $\dg y$ to $2\ip{L_{-1}x_e}{y}\,\Om\otimes\Om$. Hence $\ip{L_{-1}x_e}{y}=0$ for all $e$, so $L_{-1}y'\perp L_{-1}V_1$ and $y'=0$.

For $m=1$: $x_{e,1}x_a=\delta_{ea}\Om$ gives $\dg{x_e}_{(1)}\sum m_{ab}x_a\otimes x_b=\sum_b m_{eb}(\Om\otimes x_b+x_b\otimes\Om)$, while $\dg{x_e}_{(1)}\dg y=(x_{e,1}y)\otimes\Om+\Om\otimes(x_{e,1}y)$. Hence
\[
x_{e,1}y+\sum_bm_{eb}x_b=0 .
\]
Now $x_{e,1}\omega=x_e$, and $x_{e,1}q=\sum_b\ip{x_b}{x_{e,1}q}x_b=\sum_b\ip{x_{e,-1}x_b}{q}x_b$. Therefore
\[
m_{eb}=-\rho\,\delta_{eb}-\ip{x_{e,-1}x_b}{q}.
\]
To determine $\rho$, note that $\omega_W=\dg\omega$ is orthogonal to $\operatorname{Sym}^2V_1$, to $\dg{L_{-1}V_1}$ and to $\dg{P_2}$, so by (i) and \ref{Phi1},
\[
\frac c{16}=\varphi_X(\omega_W)=\ip{R}{\omega_W}=\ip{\rho\,\dg{\omega}}{\dg\omega}=2\bar\rho\norm\omega^2=\bar\rho\, c ,
\]
so $\rho=\tfrac1{16}$. This proves \eqref{eq:Rgeneral}. For $q'\in P_2$, the vector $\dg{q'}$ is orthogonal to $\omega_W$ and to $\operatorname{Sym}^2V_1$, so $\varphi_X(\dg{q'})=\ip{R}{\dg{q'}}=2\ip q{q'}$, which characterizes $q$.

(iv) By \ref{Phi2} and (iii), $\ip q{q'}=0$ for all $q'\in P_2$, so $q=0$. The vectors $\omega_W$ and $x_a\otimes x_a$, $1\le a\le n$, are pairwise orthogonal, with $\norm{\omega_W}^2=c$ and $\norm{x_a\otimes x_a}^2=1$. Therefore $\norm R^2=(c+n)/256$. Comparing with (ii) gives $c+n=32c$.
\end{proof}

\begin{remark}\label{rem:inputs}
\Cref{lem:current,lem:commutant} and \cref{thm:R}(i)--(iii) use only unitarity, \ref{X1}, \ref{X2} and \ref{Phi1}. By \eqref{eq:Rgeneral}, condition \ref{Phi2} is equivalent to $R$ lying in the span of $\omega_W$ and the current bilinears $x_a\otimes x_b$. Formula \eqref{eq:Rformula} gives $\varphi_X(x_a\otimes x_b+x_b\otimes x_a)=-\tfrac18\delta_{ab}$, in agreement with a direct evaluation in the twisted module: by \eqref{eq:BDM}, $\Delta_2(z)x_a=\tfrac12z^{-1/2}x_a$, and the two sheets $w=\pm z^{1/2}$ contribute the vacuum coefficient $(\tfrac12z^{-1/2})(-\tfrac12z^{-1/2})(2z^{1/2})^{-2}=-\tfrac1{16}z^{-2}$ to $Y_T(x_a\otimes x_a,z)$.
\end{remark}

\subsection{The vertex-algebraic instance}

\begin{definition}\label{def:admissible}
An \emph{admissible extension} of $V$ is a unitary vertex operator algebra $X$ with a unitary automorphism $\alpha$ with $\alpha^2=1$ such that \ref{X1} holds and $X^1$, regarded as a $\WI$-module through $\iota$, is isomorphic to $\MI$.
\end{definition}

\begin{lemma}\label{lem:weights}
An admissible extension $X$ of $V$ is a weight-one odd extension satisfying \ref{Phi1} and \ref{Phi2}; more precisely, $\varphi_X(b)=\varphi_T(b)$ for $b\in W_2$.
\end{lemma}

\begin{proof}
Since $\omega_X=\omega_{\WI}$, the operator $L_0$ of $X$ acts on $X^1\cong\MI$ as the $L_0$ of the $\WI$-module $\MI$. The weights of $T^0$ lie in $\tfrac c{16}+\ZZ_{\ge0}$ with lowest weight space $\CC\Om$, and those of $\Lhalf{\tfrac12}$ lie in $\tfrac12+\ZZ_{\geq0}$ with one-dimensional lowest weight space $\CC v_\psi$. Hence the weights of $\MI$ lie in $\tfrac{c}{16}+\tfrac\delta2+\ZZ_{\ge0}=1+\ZZ_{\ge0}$, and the lowest weight space is spanned by $\Om$ if $\delta=0$ and by $\Om\otimes v_\psi$ if $\delta=1$. This is \ref{X2}. The isomorphism $X^1\cong\MI$ intertwines zero modes; on the lowest weight vector of $\MI$, $o(b\otimes\Om_{\mathrm{Is}})$ acts by $\varphi_T(b)$ and $o(\omega_{\mathrm{Is}})$ acts by $\tfrac12$. Conditions \ref{Phi1} and \ref{Phi2} now follow from \cref{lem:BDMcoeff}.
\end{proof}

\begin{corollary}\label{cor:dim}
If $V$ admits an admissible extension, then $\dim V_1=31c$.
\end{corollary}

\begin{proof}
Combine \cref{lem:weights} with \cref{thm:R}(iv).
\end{proof}

\section{Recognition from the weight-one Lie algebra}\label{sec:lattice}

\begin{proposition}\label{prop:affine-recognition}
Let $V$ be a simple unitary vertex operator algebra of CFT type, with finite-dimensional homogeneous subspaces and central charge $c\in\{8,16\}$. If $\dim V_1=31c$, then $V\cong V_{E_8}$ when $c=8$, and $V$ is isomorphic to one of $V_{E_8\oplus E_8}$, $V_{D_{16}^+}$, $V_{D_{16}}$ when $c=16$.
\end{proposition}

\begin{proof}
Put $\g=V_1$; it is reductive with compact real form $\g_\RR$ by \cref{lem:wt12}(ii). Let $r=\rank\g$.

\emph{Step 1: $r\le c$.} Let $\mathfrak t\subset\g_\RR$ be a maximal abelian subalgebra and choose an orthonormal basis $\eta^1,\dots,\eta^r$ of $i\mathfrak t\subset V_1^h$. Since $\eta^l_{(0)}\eta^{l'}=0$ and $\eta^l_{(1)}\eta^{l'}=\delta_{ll'}\Om$, the modes satisfy $[\eta^l_m,\eta^{l'}_{m'}]=m\delta_{ll'}\delta_{m+m',0}$. Put $\omega_{\mathfrak t}=\tfrac12\sum_l\eta^l_{-1}\eta^l$. The Heisenberg relations give $\norm{\omega_{\mathfrak t}}^2=\tfrac14\sum_l\norm{\eta^l_{-1}\eta^l_{-1}\Om}^2=\tfrac r2$, and \cref{lem:wt12}(iv) gives $\ip{\eta^l_{-1}\eta^l}{\omega}=\ip{\Om}{\eta^l_1\eta^l_1\omega}=\ip{\Om}{\eta^l_1\eta^l}=1$, so $\ip{\omega}{\omega_{\mathfrak t}}=\tfrac r2$. With $\norm\omega^2=\tfrac c2$ this yields $0\le\norm{\omega-\omega_{\mathfrak t}}^2=\tfrac{c-r}2$.

\emph{Step 2: the Lie algebra.} For a simple Lie algebra the ratio of dimension to rank is $n+2$, $2n+1$, $2n+1$, $2n-1$ for $A_n,B_n,C_n,D_n$, and $7,13,13,19,31$ for $G_2,F_4,E_6,E_7,E_8$; a central summand contributes ratio one. Hence a reductive Lie algebra all of whose simple summands have rank at most $15$ satisfies $\dim\g\le31r$, with equality exactly when every summand is $E_8$, $B_{15}$ or $C_{15}$ and there is no centre. If $r<c$, then $r\le15$ and $31c=\dim\g\le31r<31c$, a contradiction; thus $r=c$. For $c=8$ the equality case forces $\g=E_8$. For $c=16$, a non-simple $\g$ has all summands of rank at most $15$, so each summand is $E_8$, $B_{15}$ or $C_{15}$; the last two leave a complement of rank one, whose ratio is at most $3$, so $\g=E_8\oplus E_8$. The simple Lie algebras of rank $16$ are $A_{16}$, $B_{16}$, $C_{16}$, $D_{16}$, of dimensions $288$, $528$, $528$, $496$. Hence $\g=E_8$ if $c=8$, and $\g=E_8\oplus E_8$ or $\g=D_{16}$ if $c=16$.

\emph{Step 3: the levels.} Let $\g_t$ be a simple ideal of $\g$, and let $(\cdot|\cdot)$ be the invariant form on $\g_t$ normalized so that long roots have square length $2$. Then $a_{(1)}b=k_t(a|b)\Om$ for $a,b\in\g_t$, for a constant $k_t$, and the vertex subalgebra generated by $\g_t$ is a highest weight module of level $k_t$ for the affine Lie algebra $\widehat{\g_t}$, generated by the vacuum vector. By \eqref{eq:ONB} and \cref{lem:wt12}(ii), the inner product of $V$ makes it a unitarizable highest weight module with respect to the compact real form, so it is integrable and $k_t\in\ZZ_{>0}$ \cite[Thm.~11.7]{Kac90}, and, being unitary and cyclic, it is irreducible, that is, isomorphic to $L_{\g_t}(k_t,0)$; cf.\ \cite{DL14}. These subalgebras commute, and their tensor product $V^{\g}$ is a unitary subalgebra of $V$ with Sugawara vector $\omega^{\g}$ of central charge
\[
c^{\g}=\sum_t\frac{k_t\dim\g_t}{k_t+h_t^\vee},\qquad h_t^\vee=30 .
\]
Each summand is strictly increasing in $k_t>0$, and its value at $k_t=1$ is $\rank\g_t$, since $\g_t$ is simply laced with Coxeter number $30$; since $\sum_t\rank\g_t=r=c$, we get $c^{\g}\ge c$, with equality precisely when all $k_t=1$. On the other hand, $L_m$ and $L^{\g}_m$ act on the generating currents by the same formulas for $m\ge-1$, and both annihilate $\Om$ for $m\ge-1$; hence $(\omega-\omega^{\g})_{(m)}$ annihilates $V^{\g}$ for $m\ge0$. In particular $L_2\omega^{\g}=L^{\g}_2\omega^{\g}=\tfrac{c^{\g}}2\Om$ and $\ip{\omega}{\omega^{\g}}=\ip{\Om}{L_2\omega^{\g}}=\tfrac{c^{\g}}2=\norm{\omega^{\g}}^2$. Therefore $0\le\norm{\omega-\omega^{\g}}^2=\tfrac{c-c^{\g}}2$, so all levels are one and $\omega^{\g}=\omega$.

\emph{Step 4: the extension.} By the Frenkel--Kac construction \cite{FK80}, $V^{\g}$ is isomorphic to the lattice vertex operator algebra $V_Q$ of the root lattice $Q\in\{E_8,\,E_8\oplus E_8,\,D_{16}\}$ of $\g$. This vertex operator algebra is regular, and its irreducible modules are the modules $V_{\lambda+Q}$, $\lambda+Q\in Q^*/Q$ \cite{Don93,DLM97}. Hence $V$, which is a module for $V^{\g}$, is a direct sum of irreducible $V^{\g}$-modules. Since $\omega^{\g}=\omega$, the $L_0$-grading of each summand is its own conformal grading, and since the homogeneous subspaces of $V$ are finite-dimensional, every multiplicity is finite. The module $V_Q$ occurs with multiplicity $\dim V_0=1$, because the other irreducible modules have positive lowest weights. If $Q$ is unimodular, $V_Q$ is the only irreducible module, and $V=V^{\g}\cong V_Q$.

Let $Q=D_{16}$. Then $Q^*/Q=\{0,v,s,t\}\cong\ZZ_2\times\ZZ_2$, where $v$ is the vector class and $s,t$ are the two spinor classes, the modules $V_{v+Q},V_{s+Q},V_{t+Q}$ have lowest weights $\tfrac12,2,2$, and the space of intertwining operators of type $\binom{V_{\lambda+\mu+Q}}{V_{\lambda+Q}\ V_{\mu+Q}}$ is one-dimensional, while all other fusion rules among these modules vanish \cite{DL93}. Write $V=V_Q\oplus(\mathsf M_s\otimes V_{s+Q})\oplus(\mathsf M_t\otimes V_{t+Q})$ with finite-dimensional multiplicity spaces $\mathsf M_s,\mathsf M_t$; the class $v$ does not occur, because the weights of $V_{v+Q}$ lie in $\frac12+\ZZ$. For $a,b\in V$ we decompose $Y(a,z)b$ according to the isotypic components of $V$; each component, restricted to irreducible summands, is an intertwining operator among irreducible $V_Q$-modules. If $\mathsf M_s$ and $\mathsf M_t$ were both nonzero, then for nonzero $a\in\mathsf M_s\otimes V_{s+Q}$ and $b\in\mathsf M_t\otimes V_{t+Q}$ every component of $Y(a,z)b$ would be an intertwining operator with target in the class $s+t=v$, which does not occur in $V$; thus $Y(a,z)b=0$, contradicting the fact that $Y(a,z)b\ne0$ for nonzero $a,b$ in a simple vertex operator algebra \cite[Prop.~11.9]{DL93}. If $\dim\mathsf M_s\ge2$, the product $Y(m\otimes a',z)(m'\otimes b')$ for $m,m'\in\mathsf M_s$ and $a',b'\in V_{s+Q}$ has values in $V_Q((z))$ and equals $\varepsilon(m,m')\mathcal Y(a',z)b'$ for a fixed nonzero intertwining operator $\mathcal Y$ and a bilinear form $\varepsilon$ on $\mathsf M_s$. Choosing $m\ne0$ and $0\ne m'\in\ker\varepsilon(m,\cdot)$ produces nonzero vectors with vanishing product, again a contradiction. The same applies to $\mathsf M_t$. Therefore $V$ is isomorphic, as a $V_Q$-module, to $V_Q$, to $V_Q\oplus V_{s+Q}$ or to $V_Q\oplus V_{t+Q}$. In the last two cases $V$ is a simple current extension, and the vertex operator algebra structure of such an extension is unique up to isomorphism \cite[Prop.~5.3]{DM04b}; since $V_{Q\cup(s+Q)}$ and $V_{Q\cup(t+Q)}$ are such extensions, $V$ is isomorphic to one of them. A sign change of one coordinate is an isometry of $D_{16}$ exchanging $s$ and $t$, so both lattices are isomorphic to $D_{16}^+$.
\end{proof}

\subsection{Proof of \cref{thm:voa}}
\Cref{cor:dim} gives $\dim V_1=31c$, and \cref{prop:affine-recognition} identifies $V$. \qed

\section{Holomorphic conformal nets}\label{sec:nets}

\subsection{The vertex operator algebra of a conformal net}\label{subsec:netsVOA}
Let $\A$ be a conformal net. By \cite[Thm.~4.1]{HT26}, $r^{L_0}$ is of trace class on $\Hh_\A$ for $0\le r<1$, so $L_0$ has finite-dimensional eigenspaces; in particular the finite-dimensionality assumption on energy eigenspaces made in \cite{HT25} holds for every conformal net. By \cite[Thm.~A]{HT25}, the space $V_\A$ of finite-energy vectors of $\Hh_\A$ carries a natural structure of a unitary vertex operator algebra whose conformal vector is given by the stress-energy tensor of $\A$ \cite[Thm.~7.11]{HT25}, and every representation $\pi$ of $\A$ in which $L_0^\pi$ has discrete spectrum and finite-dimensional eigenspaces yields a unitary $V_\A$-module $M_\pi$ on the finite-energy vectors of $\Hh_\pi$ \cite[Sect.~9]{HT25}. The kernel of $L_0$ on $V_\A$ consists of M\"obius-invariant vectors (if $L_0v=0$ then $L_1v=0$ and $\norm{L_{-1}v}^2=\ip{v}{2L_0v}=0$), hence equals $\CC\vac$; thus $V_\A$ is of CFT type and simple, with vacuum vector $\Om=\vac$.

For a test function $f$ on $S^1$ and a homogeneous $a\in V_\A$ of weight $k$ we use the smeared field
\begin{equation}\label{eq:smearing}
Y(a,f)=\overline{\int_{S^1}f(z)\,z^kY(a,z)\,\frac{dz}{2\pi iz}}\,,
\end{equation}
the closure being taken from the core $V_\A$, as in \cite[Def.~8.2]{HT25}. For $f=1$ it restricts on $V_\A$ to the zero mode $o(a)$. The same convention is used on the modules $M_\pi$ \cite[Def.~9.4]{HT25}. The reconstruction is inverse to the construction of a net from an AQFT-local unitary vertex operator algebra: $\A\cong\A_{V_\A}$ \cite[Thm.~8.9]{HT25}. We also use the following uniqueness result: a unitary M\"obius vertex algebra structure on the finite-energy vectors of a M\"obius covariant net is uniquely determined as soon as its vacuum and M\"obius representation agree with those of the net and a generating family of quasi-primary fields is affiliated with its local algebras \cite[Prop.~4.6]{RTT22}.

\begin{proposition}\label{prop:reconstruction-naturality}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For conformal nets $\A_1,\A_2$, the canonical identification of finite-energy vectors gives an equality of unitary vertex operator algebras $V_{\A_1\otimes\A_2}=V_{\A_1}\otimes V_{\A_2}$. For positive-energy representations $\pi_1,\pi_2$ with discrete spectrum and finite-dimensional eigenspaces, it also gives $M_{\pi_1\otimes\pi_2}=M_{\pi_1}\otimes M_{\pi_2}$.
\item A vacuum-preserving gauge unitary of $\A$, commuting with the conformal symmetry, restricts to a unitary automorphism of $V_\A$.
\item Let a finite group $G$ act on $\A$ by such gauge unitaries and let $\N=\A^G$ be the fixed-point net in its vacuum representation on $\Hh_\A^G$. Then $V_\N=(V_\A)^G$ as unitary vertex operator algebras. The natural representation of $\N$ on $\Hh_\A$ reconstructs to the restriction of the vertex operators of $V_\A$ to $(V_\A)^G$, and the same holds on each reducing positive-energy $\N$-subrepresentation of $\Hh_\A$ which commutes with the conformal symmetry.
\item On every reconstructed module $M_\pi$, the modes of the conformal vector are the Virasoro operators of the representation $\pi$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Put $V_l=V_{\A_l}$. The tensor-product vertex operator algebra $V_1\otimes V_2$ has the vacuum and M\"obius representation of $\A_1\otimes\A_2$. It is generated by the quasi-primary states $a\otimes\Om$ and $\Om\otimes b$, with $a,b$ quasi-primary in their respective factors, whose closed smeared fields are $Y_{V_1}(a,f)\otimes1$ and $1\otimes Y_{V_2}(b,f)$. These are affiliated with $\A_1(I)\,\bar\otimes\,\A_2(I)$ for $\operatorname{supp}(f)\subset I$ by \cite[Prop.~8.8]{HT25}, and the algebraic tensor product of the finite-energy cores is a core for each of them. Both structures have the conformal vector $\omega_1\otimes\Om+\Om\otimes\omega_2$, since by \cite[Thm.~7.11]{HT25} the conformal vector of $V_{\A_1\otimes\A_2}$ is given by the stress-energy tensor of $\A_1\otimes\A_2$, which is the sum of those of the factors. As in the proof of \cite[Thm.~8.9(ii)]{HT25}, \cite[Prop.~4.6]{RTT22} applies to both structures and proves their equality. The representation assertion follows from the characterization
\begin{equation}\label{eq:HT-module-characterization}
 \pi_I\big(Y_{V_\A}(v,f)\big)=Y^{M_\pi}(v,f),
 \qquad \operatorname{supp}(f)\subset I,
\end{equation}
including its uniqueness statement, in \cite[Thm.~9.5(ii)]{HT25}: on the two generating families above, both candidate module structures have the fields $Y^{M_{\pi_1}}(a,f)\otimes1$ and $1\otimes Y^{M_{\pi_2}}(b,f)$, so their modes, and hence their actions of the tensor-product vertex operator algebra, coincide.

(2) Let $\Gamma$ be the gauge unitary and consider the conjugated structure $Y^\Gamma(v,z)=\Gamma Y_{V_\A}(\Gamma^{-1}v,z)\Gamma^{-1}$. It has the same vacuum and M\"obius representation, and its smeared fields are affiliated with $\A(I)$ because $\Gamma\A(I)\Gamma^{-1}=\A(I)$. By \cite[Prop.~4.6]{RTT22}, $Y^\Gamma=Y_{V_\A}$. Thus $\Gamma$ restricts to an automorphism of $V_\A$, and this automorphism is unitary.

(3) Set $V=V_\A$, $V'=V^G$, and let $p=|G|^{-1}\sum_{\Gamma\in G}\Gamma$ (identifying $G$ with the gauge unitaries) be the projection onto $\Hh_\A^G$. Then $V'=pV$, its Hilbert completion is $\Hh_\A^G$, and the conformal vector lies in $V'$.

\emph{Affiliation.} For $v\in V'$ let $T$ be the closed smeared field $Y_V(v,f)$, with $\operatorname{supp}(f)\subset I$. By (2), $T$ commutes with every gauge unitary, including the domains of $T$ and $T^*$. Since $T$ is affiliated with $\A(I)$, its polar partial isometry and the spectral projections of $|T|$ belong to $\A(I)^G$; hence $T$ is affiliated with $\A(I)^G$.

\emph{Reduction.} The projection $p$ reduces $T$, and its restriction to $p\Hh_\A$ is the closed smeared field $Y_{V'}(v,f)$: if $\xi\in p\Hh_\A\cap\operatorname{Dom}(T)$ and $\xi_m\in V$ converge to $\xi$ in the graph norm of $T$, then $p\xi_m\in V'$ converge to $\xi$ in the same graph norm. Compressing the local affiliations to $\Hh_\A^G$ shows that $V'$ is AQFT-local.

\emph{Identification of nets.} The compression $\jmath_I\colon\A(I)^G\to B(\Hh_\A^G)$, $\jmath_I(Z)=Z|_{\Hh_\A^G}$, is normal and faithful, because $\vac$ is separating for $\A(I)$, and its range is $\N(I)$. Since $V'$ is AQFT-local, \cite[Prop.~4.8]{RTT22} shows that $\A_{V'}(I)$, the von Neumann algebra generated by the fields $Y_{V'}(v,f)$ with $\operatorname{supp}f\subset I$, defines a conformal net on $\Hh_\A^G$, covariant for the same representation of the diffeomorphism group, and the affiliation above gives $\A_{V'}(I)\subset\N(I)$. As in the proof of \cite[Thm.~8.9(i)]{HT25}, \cite[Lemma~2.2]{KL04} implies $\A_{V'}=\N$, and \cite[Thm.~8.9(ii)]{HT25} gives $V_\N=V'$.

\emph{The natural representation.} The natural representation of $\N$ on $\Hh_\A$ is $\jmath_I^{-1}$ followed by the inclusion $\A(I)^G\subset B(\Hh_\A)$. Normal isomorphisms act on affiliated operators through their polar decompositions, so the reduction step gives $\jmath_I^{-1}\big(Y_{V'}(v,f)\big)=Y_V(v,f)$. By \eqref{eq:HT-module-characterization}, the reconstructed $V'$-module structure on the finite-energy vectors of $\Hh_\A$ is the restriction of $Y_V$. A projection onto an $\N$-subrepresentation which commutes with the conformal symmetry preserves finite-energy vectors and reduces all these affiliated operators; repeating the reduction argument proves the assertion for that subrepresentation.

(4) This is \cite[Cor.~9.6]{HT25}.
\end{proof}

\begin{proposition}\label{prop:lattice-net-recovery}
If $V_\A$ is isomorphic to the vertex operator algebra $V_L$ of a positive-definite even lattice $L$, then $\A$ is isomorphic to the lattice net $\A_L$ of \cite{DX06}.
\end{proposition}

\begin{proof}
Transporting the inner product of $V_\A$ along the isomorphism makes $V_L$ a unitary vertex operator algebra; its unitary structure is unique up to unitary isomorphism \cite[Sect.~5]{CKLW18}. Henriques--Tener recovery gives $\A\cong\A_{V_\A}\cong\A_{V_L}$ \cite[Thm.~8.9]{HT25}, and the latter net is isomorphic to the lattice net of \cite{DX06} by \cite[Thm.~3.48]{Gui26}.
\end{proof}

\subsection{The permutation orbifold of a holomorphic net}
Let $\A$ be holomorphic with central charge $c$ and $\Hh_\A\ne\CC\vac$. By \cref{thm:A}, $c\in8\ZZ_{>0}$. We use \cref{prop:orbifold} with $\Cat$ the category of Hilbert spaces, so $\Dg=1$ and $\Irr(\Cat)=\{0\}$.

\begin{proposition}\label{prop:holo-orbifold}
$\Rep(\Perm)$ is pointed with simple objects $\lambda_0^+$, $\chi=\lambda_0^-$, $\tau=\tau_0^+$, $\tau_0^-$, all of dimension one, and fusion group $\ZZ_2\times\ZZ_2$. The twist of $\tau$ is $e^{2\pi ic/16}=(-1)^{c/8}$, its lowest weight is $c/16$, and its lowest energy space is $\CC\vac$.
\end{proposition}

\begin{proof}
The list of sectors and their dimensions is \cref{prop:orbifold}(i) with $\Dg=1$. All sectors are invertible, $\tau$ and $\tau_0^-$ are self-dual by \cref{lem:selfdual}, and $\chi$ is self-dual since $\chi\otimes\chi$ is untwisted of dimension one and contains the vacuum by \cref{prop:orbifold}(iii). Hence every nontrivial element of the fusion group has order two, and the group is $\ZZ_2\times\ZZ_2$. The remaining assertions are \cref{prop:orbifold}(i),(ii).
\end{proof}

\subsection{A bosonic simple current of weight one}
Let $\Is$ be the Ising net, that is, the Virasoro net of central charge $\tfrac12$. It is completely rational, with irreducible sectors of lowest weights $0,\tfrac1{16},\tfrac12$ \cite{KL04}; the sector $\psi$ of lowest weight $\tfrac12$ is invertible of order two with $\theta_\psi=-1$ and one-dimensional lowest energy space $\CC v_\psi$. For $c\in\{8,16\}$ and $\delta=2-c/8$ put
\[
\N=\Perm\otimes\Is^{\otimes\delta},\qquad
\gamma=\tau\otimes\psi^{\otimes\delta}.
\]

\begin{proposition}\label{prop:extension}
The sector $\gamma$ of $\N$ is invertible of order two, with $\theta_\gamma=1$, lowest weight $h_\gamma=1$ and one-dimensional lowest energy space. There is an irreducible local conformal net $\Next\supset\N$ with $[\Next:\N]=2$ and vacuum Hilbert space $\Hh_{\Next}=\Hh_\N\oplus\Hh_\gamma$, carrying a gauge action of $\ZZ_2$ with $\Next^{\ZZ_2}=\N$, in which the generator acts by $\pm1$ on the two summands and commutes with the conformal symmetry.
\end{proposition}

\begin{proof}
For $c=16$, \cref{prop:holo-orbifold} gives $h_\gamma=1$, $\theta_\gamma=1$ and $\gamma\otimes\gamma\cong\lambda_0^+$. For $c=8$, $h_\gamma=\tfrac12+\tfrac12=1$, $\theta_\gamma=(-1)(-1)=1$, and $\gamma\otimes\gamma$ is the vacuum. In both cases the lowest energy space is one-dimensional. For an invertible sector of order two with trivial twist the self-braiding is trivial, so the local simple current extension theorem \cite[Lemma~2.1]{KL06} applies to $\{\mathrm{id},\gamma\}$; equivalently, $\mathrm{id}\oplus\gamma$ carries a commutative Q-system \cite{LR95,BKLR15}. The resulting extension has index two, vacuum representation $\mathrm{id}\oplus\gamma$, and a dual $\ZZ_2$ gauge action with fixed points $\N$.

The extension is diffeomorphism covariant, being a finite-index local extension of the Virasoro subnet of $\N$ \cite[Prop.~3.7]{Car04}. The local implementers of diffeomorphisms lie in the Virasoro subnet, hence in $\N(I)\subset\Next(I)$, and are fixed by the gauge action; therefore the gauge action commutes with the conformal symmetry (see also \cite{Car05}). In particular the two summands carry the conformal Hamiltonians of $\mathrm{id}$ and $\gamma$.
\end{proof}

\subsection{The primary coefficient in the covering representation}
This subsection verifies condition \ref{Phi2} on the net side. The argument uses bounded annulus insertions before passing to a smeared boundary limit, and therefore applies without polynomial energy bounds for the reconstructed fields.

\begin{lemma}[Primary fields under a local square-root coordinate change]\label{lem:sqrt-covariance}
Let $\A$ be a conformal net and $V=V_\A$. Let $a\in V_k$ satisfy $L_ma=0$ for $m>0$. Let $I\Subset J\subset S^1$ be proper intervals on which a branch $H(z)=\pm\sqrt z$ is defined, and choose $h\in\mathrm{Diff}^+(S^1)$ which agrees with $H$ on a neighbourhood of $\overline J$. For $f\in C_c^\infty(I)$ define $f_H\in C_c^\infty(H(I))$, extended by zero, by
\[
 f_H(H(z))=2^{1-k}f(z).
\]
Then, as closed operators,
\[
 U(h)Y(a,f)U(h)^*=Y(a,f_H).
\]
\end{lemma}

The factor $2^{1-k}$ is the Jacobian of $w=H(z)$ in \eqref{eq:smearing}: $z^kH'(z)^k=2^{-k}w^k$ and $dz/z=2\,dw/w$.

\begin{proof}
We use the notation and the point insertions of \cite[Sects.~4, 6 and 8]{HT25}. The set $\mathrm{Ann}^{\ell_0}_{\le ?}=\bigcup_{r>0}\mathrm{Ann}^{\ell_0}_{\le r}$ (cf.\ \cite[Def.~7.8]{HT25}) consists of the annuli whose inverse outgoing boundary parametrization extends to a holomorphic embedding into $\mathbb D\setminus\{0\}$; we identify such annuli with their embedded images, whose outer boundary is $S^1$ with the identity parametrization. For $\Sigma\in\mathrm{Ann}^{\ell_0}_{\le ?}$ with a lift in $\mathrm{Ann}_c$ and $f$ supported away from the incoming boundary of $\Sigma$, \cite[Prop.~8.4]{HT25} and its proof show that $Y(a,f)\Sigma$ is bounded and is the norm limit of $\int f(z)z^k\Sigma[a(rz)]\,\frac{dz}{2\pi iz}$ as $r\to1^-$.

\emph{The annuli.} Choose a nonnegative smooth function $\chi_0$ supported compactly in $J$ and strictly positive on $\operatorname{supp} f$. For small $\varepsilon>0$ let
\[
 \Sigma=\{re^{i\phi}:e^{-\varepsilon\chi_0(e^{i\phi})}\le r\le1\},
\]
with outer parametrization the identity and inner parametrization $e^{i\phi}\mapsto e^{-\varepsilon\chi_0(e^{i\phi})}e^{i\phi}$. This is a thin annulus in the sense of \cite[Def.~4.1]{HT25}, it lies in $\mathrm{Ann}^{\ell_0}_{\le ?}$, and its inner boundary is disjoint from $\operatorname{supp}f$. Let $\Sigma_h$ be the completely thin annulus of $h$ \cite[Sect.~4.1]{HT25}, with lift chosen in $\mathrm{Diff}_c(S^1)\subset\mathrm{Ann}_c$ so that its operator is $U(h)$, and similarly for $h^{-1}$. The welded annulus $\Sigma'=\Sigma_h\cup \Sigma\cup \Sigma_{h^{-1}}$ again lies in $\mathrm{Ann}^{\ell_0}_{\le ?}$: an embedding is obtained by mapping the thick part of $\Sigma$ by $H$ and its thin part by $h$; these maps agree near the ends of the thick part, because $h=H$ near $\overline J\supset\operatorname{supp}\chi_0$. In the image the inner radius at $w=H(e^{i\phi})$ is $e^{-\varepsilon\chi_0(e^{i\phi})/2}$, the annulus is thin elsewhere, the outer parametrization is the identity, and the image lies in the closed unit disc and avoids $0$. This map is an isomorphism in the sense of \cite[Def.~4.1]{HT25}: it is continuous, holomorphic on the interior and smooth on both boundary circles. Its inner boundary is disjoint from $\operatorname{supp}f_H$. Choosing a lift of $\Sigma$ and giving $\Sigma'$ the product lift, and writing $\Sigma,\Sigma'$ also for the represented operators on $\Hh_\A$, we have $\Sigma'=U(h)\Sigma U(h)^*$.

\emph{Transport of insertions.} For $z$ in the thick part of $\Sigma$,
\begin{equation}\label{eq:transport-insertion}
 U(h)\Sigma[a(z)]U(h)^*=H'(z)^k\Sigma'[a(H(z))].
\end{equation}
This follows from the coordinate-free definition of point insertions and its independence of choices \cite[Eqs.~(72)--(73) and Lemma~6.9]{HT25} and the composition law \cite[Eq.~(76)]{HT25}, applied to multiplication on the left and right by the completely thin annuli $\Sigma_h$ and $\Sigma_{h^{-1}}$, together with the isomorphism of the welded annulus with the embedded annulus $\Sigma'$ described above, which sends $z$ to $H(z)$; the boundary-parametrization relation is \cite[Lemma~6.10]{HT25}. By \cite[Lemma~6.4 and Eq.~(68)]{HT25}, a change of local coordinate acts on inserted states through $\operatorname{Aut}(\CC[[t]])$; since $a$ is primary, its positive Virasoro modes vanish and the coordinate change acts on $a$ by the factor $H'(z)^k$.

\emph{Boundary limit.} For $0<r<1$ close to one, integrate \eqref{eq:transport-insertion} with $z$ replaced by $rz$. By \cite[Prop.~8.4]{HT25} and its proof,
\[
 \int f(z)z^k\Sigma[a(rz)]\frac{dz}{2\pi iz}
 \longrightarrow Y(a,f)\Sigma
\]
in operator norm. On the transformed side put $w=H(z)$ and use $H(rz)=\sqrt r\,w$, $H'(rz)=r^{-1/2}w/(2z)$ and $dz/z=2\,dw/w$. The transformed integral equals
\[
 r^{-k/2}\int f_H(w)w^k\Sigma'[a(\sqrt r\,w)]\frac{dw}{2\pi iw},
\]
which tends in operator norm to $Y(a,f_H)\Sigma'$ by the same proposition. Consequently
$\bigl(U(h)Y(a,f)U(h)^*\bigr)\Sigma'=Y(a,f_H)\Sigma'$.

\emph{Cores.} By \cite[Lemma~7.9 and Remark~8.6]{HT25}, applied to $\Sigma,\Sigma'\in\mathrm{Ann}^{\ell_0}_{\le ?}$, the range of $\Sigma$ contains $V$ and is a core for $Y(a,f)$, and the range of $\Sigma'$ contains $V$ and is a core for $Y(a,f_H)$. Since $\operatorname{Ran}\Sigma'=U(h)\operatorname{Ran}\Sigma$, the two closed operators in the assertion agree on a common core, hence coincide.
\end{proof}

\begin{proposition}[Weight-two primary coefficient in the covering representation]\label{prop:soliton-primary}
Let $\A$ be holomorphic, $V=V_\A$, and let $\pi^{\mathrm{cov}}=\tau\oplus\tau_0^-$ be the covering representation \eqref{eq:LX-cover} on $\Hh_\A$. Identify $V_\Perm=(V\otimes V)^\sigma$ by \cref{prop:reconstruction-naturality}. Then, on $V=\Hh_\A^{\mathrm{f.e.}}$,
\begin{equation}\label{eq:primary-zero-mode}
 o_{M_{\pi^{\mathrm{cov}}}}(\dg q)=\tfrac12\,o_V(q)\qquad(q\in P_2).
\end{equation}
In particular $\ip{\vac}{o_{M_{\tau}}(\dg q)\vac}=0$ for every $q\in P_2$.
\end{proposition}

\begin{proof}
Let $q\in P_2$, so $L_mq=0$ for all $m>0$.

\emph{Step 1: the covering formula.} Fix a proper interval $I$ and $f\in C_c^\infty(I)$, and let $h_+,h_-$ be as in \eqref{eq:LX-cover}. The operator $\operatorname{Ad}U(h)$ on $\A(I)$ depends only on $h|_I$: if $h,h'$ agree on $I$, then $h^{-1}h'$ fixes $I$ pointwise and acts trivially on $\A(I)$ by the axioms of a conformal net. Hence $h_\pm$ may be chosen to agree with the branches on a neighbourhood of any $\overline J$ with $I\Subset J$, as required in \cref{lem:sqrt-covariance}. On $\Perm(I)$ the right-hand side of \eqref{eq:LX-cover} does not depend on the labelling of the branches, so the formula describes $\pi^{\mathrm{cov}}_I$ for every proper interval $I$; in particular $\pi^{\mathrm{cov}}$ is a representation of $\Perm$ defined on all intervals of $S^1$, as required in \cite[Thm.~9.5]{HT25}.

\emph{Step 2: the transported fields.} Let $T_q=Y(q,f)$ with core $V$. By \cref{lem:sqrt-covariance} with $k=2$,
\[
 U(h_\pm)\,T_q\,U(h_\pm)^*=Y(q,f_\pm),\qquad f_\pm(w)=\tfrac12f(w^2)\ \text{ on }h_\pm(I),
\]
and $f_\pm=0$ elsewhere; thus $f_++f_-=\tfrac12f\circ p$ with $p(w)=w^2$.

\emph{Step 3: the diagonal field.} On $\Hh_\A\otimes\Hh_\A$ the field of $\dg q$ is
$T_\Delta=\overline{(T_q\otimes1+1\otimes T_q)|_{V\otimes_{\mathrm{alg}}V}}$. The algebraic tensor product is a core, in the joint graph norm, for the sum on $\operatorname{Dom}(T_q\otimes1)\cap\operatorname{Dom}(1\otimes T_q)$: with $P_m=1_{[0,m]}(|T_q|)$, first approximate a vector of this intersection by $(P_m\otimes P_m)\xi$ in both graph norms; on the range of $P_m\otimes P_m$ the two operators are bounded, so finite sums of simple tensors suffice; finally approximate their factors by vectors of the core $V$. Hence $T_\Delta$ is the closure of the sum on the full intersection domain. The normal isomorphism $\pi^{\mathrm{cov}}_I$ of type~III factors is spatial and acts on affiliated operators by conjugation with an implementing unitary, as in \cite[Sect.~9]{HT25}; by \eqref{eq:LX-cover} and Step~2 it carries $T_\Delta$ to the closure of $Y(q,f_+)+Y(q,f_-)$ on the intersection of their domains, which contains $V$.

\emph{Step 4: identification with the module field.} By \cref{prop:reconstruction-naturality}(3) for $\Perm\subset\A\otimes\A$, $T_\Delta$ is the image of the $V_\Perm$-field $Y^{V_\Perm}(\dg q,f)$ under the natural representation, so $\pi^{\mathrm{cov}}_I(Y^{V_\Perm}(\dg q,f))=\pi^{\mathrm{cov}}_I(T_\Delta)$. The finite-energy space of $\pi^{\mathrm{cov}}$ is $V$, by \eqref{eq:cov-L0}, and by \cite[Thm.~9.5(ii)]{HT25} the left-hand side is the closed field $Y^{M_{\pi^{\mathrm{cov}}}}(\dg q,f)$ with core $V$. Therefore
\[
 Y^{M_{\pi^{\mathrm{cov}}}}(\dg q,f)\xi=Y(q,f_+)\xi+Y(q,f_-)\xi=Y\bigl(q,\tfrac12f\circ p\bigr)\xi\qquad(\xi\in V).
\]

\emph{Step 5: the zero mode.} Choose a finite smooth partition of unity $1=\sum_lf_l$ subordinate to proper intervals and apply Step~4 to each $f_l$; this is the argument used for the uniqueness statement in the proof of \cite[Thm.~9.5]{HT25}, where the modes of a module are written as finite sums of localized smeared fields. On $V$ the sum of the left-hand sides is $o_{M_{\pi^{\mathrm{cov}}}}(\dg q)$, and the sum of the right-hand sides is $Y(q,\tfrac12)=\tfrac12o_V(q)$; this is \eqref{eq:primary-zero-mode}. Finally $o_V(q)\vac=q_{(1)}\Om=0$, and $\vac$ lies in the summand $\tau$.
\end{proof}

\subsection{Proof of \cref{thm:nets}}
Let $\A$ be holomorphic with $0<c<24$ (\cref{subsec:nets}). By \cref{thm:A}, $c\in\{8,16\}$. Put $V=V_\A$ and $\delta=2-c/8$.

\emph{Step 1: the vertex operator algebra $V$.} By \cref{subsec:netsVOA}, $V$ is a simple unitary vertex operator algebra of CFT type with finite-dimensional homogeneous subspaces and central charge $c$.

\emph{Step 2: the extension.} Let $\N$, $\gamma$ and $\Next$ be as in \cref{prop:extension}. Put $X=V_{\Next}$, and let $\alpha$ be the restriction of the gauge involution, a unitary automorphism of $X$ by \cref{prop:reconstruction-naturality}(2). Write $X^0,X^1$ for its eigenspaces.

\emph{Step 3: identification of the two parts.} \Cref{prop:reconstruction-naturality}(1) and (3), applied to $\Perm\subset\A\otimes\A$, to $\N=\Perm\otimes\Is^{\otimes\delta}$ and to $\N\subset\Next$, give unitary identifications preserving conformal vectors,
\[
 X^0=V_\N=W\otimes V_{\Is}^{\otimes\delta},
 \qquad X^1=M_\gamma=M_{\tau}\otimes M_\psi^{\otimes\delta},
 \qquad W=(V\otimes V)^\sigma ,
\]
and $V_{\Is}\cong\Lhalf0$, because $\Lhalf0$ is AQFT-local with net $\Is$ \cite{CKLW18} and \cite[Thm.~8.9(ii)]{HT25}. Thus \ref{X1} holds.

\emph{Step 4: the criterion.} By \cref{prop:extension}, the conformal Hamiltonian of $\Next$ has spectrum in $1+\ZZ_{\ge0}$ on $\Hh_\gamma$, with one-dimensional lowest eigenspace spanned by $\vac$ ($\delta=0$) or $\vac\otimes v_\psi$ ($\delta=1$); by \cref{prop:reconstruction-naturality}(4) this is \ref{X2}, so $X$ is a weight-one odd extension of $V$. By \cref{prop:reconstruction-naturality}(1),(4), $o(\omega_W)$ acts on $M_\tau$ as $L_0^\tau=\tfrac12L_0+\tfrac c{16}$, hence by $c/16$ on $\vac$, and $o(\omega_{\mathrm{Is}})$ acts on $v_\psi$ by $\tfrac12$; this is \ref{Phi1}. By \cref{prop:reconstruction-naturality}(1), $\varphi_X(\dg q)=\ip{\vac}{o_{M_\tau}(\dg q)\vac}$, which vanishes by \cref{prop:soliton-primary}; this is \ref{Phi2}. \Cref{thm:R}(iv) yields $\dim V_1=31c$.

\emph{Step 5: recognition and holomorphy.} \Cref{prop:affine-recognition} identifies $V$ with $V_L$, where $L=E_8$ for $c=8$ and $L\in\{E_8\oplus E_8,D_{16}^+,D_{16}\}$ for $c=16$. \Cref{prop:lattice-net-recovery} identifies $\A$ with the lattice net $\A_L$, whose irreducible sectors are indexed by $L^*/L$ and all have statistical dimension one \cite{DX06}. Hence $1=\mu(\A)=\mu(\A_L)=|L^*/L|$, which excludes $D_{16}$, whose discriminant group has order four. The remaining lattices are those in \cref{thm:nets}, and their vertex operator algebras are rational, $C_2$-cofinite and holomorphic \cite{Don93,DLM97}. \qed

\begin{corollary}\label{cor:consequences}
Let $\A$ be as in \cref{thm:nets}. Then $\dim(V_\A)_1=31c$, and the vacuum character is
\[
\operatorname{Tr}_{\Hh_\A}q^{L_0-c/24}=\frac{E_4(\tau_{\mathbb H})}{\eta(\tau_{\mathbb H})^{8}}\quad(c=8),\qquad \operatorname{Tr}_{\Hh_\A}q^{L_0-c/24}=\frac{E_4(\tau_{\mathbb H})^2}{\eta(\tau_{\mathbb H})^{16}}\quad(c=16),
\]
where $q=e^{2\pi i\tau_{\mathbb H}}$ with $\tau_{\mathbb H}$ in the upper half plane. In particular the character is invariant under $\tau_{\mathbb H}\mapsto-1/\tau_{\mathbb H}$.
\end{corollary}

\begin{proof}
The character of $V_L$ is $\Theta_L/\eta^{\rank L}$, and the theta series of the even unimodular lattices of rank $8$ and $16$ are $E_4$ and $E_4^2$ \cite{CS99}.
\end{proof}

\section{Consistency checks and remarks}\label{sec:remarks}

\subsection{The lattice examples}\label{subsec:lattice-check}
Let $L\in\{E_8,\,E_8\oplus E_8,\,D_{16}^+,\,D_{16}\}$ and $V=V_L$, so that $c=\rank L$ and $V_1=\g$ is the simply laced Lie algebra of the root system of $L$, at level one. Every simple component of $\g$ has dual Coxeter number $30$, and the conformal vector is the Sugawara vector
\[
\omega=\frac1{62}\sum_ax_{a,-1}x_a
\]
for a basis as in \eqref{eq:ONB}. The diagonal currents $\dg{x_a}$ generate an affine vertex subalgebra of $W$ at level two with Sugawara vector
\[
\omega_{\mathrm{diag}}=\frac{1}{64}\sum_a\dg{x_a}_{-1}\dg{x_a}=\frac1{64}\Bigl(62\,\omega_W+2\sum_ax_a\otimes x_a\Bigr)
\]
of central charge $2\dim\g/32=\tfrac{31c}{16}$. The coset Virasoro vector is therefore
\[
\omega_W-\omega_{\mathrm{diag}}=\frac1{32}\Bigl(\omega_W-\sum_ax_a\otimes x_a\Bigr)=\frac12\,R,
\]
with $R$ as in \eqref{eq:Rformula}, and its central charge is $2c-\tfrac{31c}{16}=\tfrac c{16}$. Consequently $\norm{R}^2=4\cdot\tfrac12\cdot\tfrac c{16}=\tfrac c8$, in agreement with \cref{thm:R}(ii). In a weight-one odd extension of $V_L$ satisfying \ref{Phi1} and \ref{Phi2}, the vector $\tfrac12s$ is the Sugawara vector of the Heisenberg field $j$, of central charge one; by \eqref{eq:Rdef} and \cref{thm:R}(i) it is the sum of the coset vector $\tfrac12R$, of central charge $\tfrac{c}{16}$, and, when $c=8$, the Ising vector $\omega_{\mathrm{Is}}$ of central charge $\tfrac12$. The central charges add up to $\tfrac c{16}+\tfrac\delta2=1$. For $c=8$ this is the classical decomposition $E_{8,1}\otimes E_{8,1}\supset E_{8,2}\otimes\Lhalf0$. The lattice $D_{16}$ also satisfies $\dim V_1=31c$; in \cref{thm:nets} it is excluded by holomorphy.

\subsection{Remarks}
The dimension formula $\dim(V_\A)_1=31c$ is obtained before any rationality property of $V_\A$ is established, and regularity is used only for the explicitly identified level-one affine subalgebra. The net-theoretic input consists of the reconstruction statements for tensor products and finite-group fixed points in \cref{prop:reconstruction-naturality} and of the primary-field identity \eqref{eq:primary-zero-mode} in the covering representation; the comparison with the Barron--Dong--Mason module enters only through the two values in \ref{Phi1} and \ref{Phi2}.

For $c=24$, the lowest component of the covering representation has weight $\tfrac32$, and tensoring with the Ising fermion produces a boson of weight two. The lowest odd vector then has weight two, and the analogous norm computation takes place in weight four, where the zero-mode functional is not determined by \ref{Phi1} and \ref{Phi2}. The methods of this paper do not give a classification at $c=24$.



\begin{thebibliography}{GHMR85}

\bibitem[BK01]{BK01}
B.~Bakalov and A.~Kirillov, Jr.,
\emph{Lectures on tensor categories and modular functors},
University Lecture Series \textbf{21}, Amer. Math. Soc., Providence, RI, 2001.

\bibitem[Ban97]{Ban97}
P.~Bantay,
\emph{The Frobenius--Schur indicator in conformal field theory},
Phys. Lett. B \textbf{394} (1997), 87--88.

\bibitem[BDM02]{BDM02}
K.~Barron, C.~Dong and G.~Mason,
\emph{Twisted sectors for tensor product vertex operator algebras associated to permutation groups},
Comm. Math. Phys. \textbf{227} (2002), 349--384.

\bibitem[Bis20]{Bis20}
M.~Bischoff,
\emph{A remark about the anomalies of cyclic holomorphic permutation orbifolds},
Internat. J. Math. \textbf{31} (2020), 2050080; arXiv:1812.11910.

\bibitem[BKLR15]{BKLR15}
M.~Bischoff, Y.~Kawahigashi, R.~Longo and K.-H.~Rehren,
\emph{Tensor categories and endomorphisms of von Neumann algebras, with applications to quantum field theory},
SpringerBriefs in Mathematical Physics \textbf{3}, Springer, Cham, 2015.

\bibitem[BHS98]{BHS98}
L.~Borisov, M.~B.~Halpern and C.~Schweigert,
\emph{Systematic approach to cyclic orbifolds},
Internat. J. Modern Phys. A \textbf{13} (1998), 125--168.

\bibitem[Car04]{Car04}
S.~Carpi,
\emph{On the representation theory of Virasoro nets},
Comm. Math. Phys. \textbf{244} (2004), 261--284.

\bibitem[Car05]{Car05}
S.~Carpi,
\emph{On the uniqueness of diffeomorphism symmetry in conformal field theory},
Comm. Math. Phys. \textbf{258} (2005), 203--221.

\bibitem[CKLW18]{CKLW18}
S.~Carpi, Y.~Kawahigashi, R.~Longo and M.~Weiner,
\emph{From vertex operator algebras to conformal nets and back},
Mem. Amer. Math. Soc. \textbf{254} (2018), no.~1213.

\bibitem[CS99]{CS99}
J.~H.~Conway and N.~J.~A.~Sloane,
\emph{Sphere packings, lattices and groups}, 3rd ed.,
Grundlehren der Mathematischen Wissenschaften \textbf{290}, Springer, New York, 1999.

\bibitem[DL93]{DL93}
C.~Dong and J.~Lepowsky,
\emph{Generalized vertex algebras and relative vertex operators},
Progress in Mathematics \textbf{112}, Birkh\"auser, Boston, 1993.

\bibitem[DL14]{DL14}
C.~Dong and X.~Lin,
\emph{Unitary vertex operator algebras},
J. Algebra \textbf{397} (2014), 252--277.

\bibitem[DLM96]{DLM96}
C.~Dong, H.~Li and G.~Mason,
\emph{Compact automorphism groups of vertex operator algebras},
Internat. Math. Res. Notices \textbf{1996}, no.~18, 913--921.

\bibitem[DLM97]{DLM97}
C.~Dong, H.~Li and G.~Mason,
\emph{Regularity of rational vertex operator algebras},
Adv. Math. \textbf{132} (1997), 148--166.

\bibitem[DM04a]{DM04a}
C.~Dong and G.~Mason,
\emph{Holomorphic vertex operator algebras of small central charge},
Pacific J. Math. \textbf{213} (2004), 253--266.

\bibitem[DM04b]{DM04b}
C.~Dong and G.~Mason,
\emph{Rational vertex operator algebras and the effective central charge},
Int. Math. Res. Not. \textbf{2004}, no.~56, 2989--3008.

\bibitem[Don93]{Don93}
C.~Dong,
\emph{Vertex algebras associated with even lattices},
J. Algebra \textbf{161} (1993), 245--265.

\bibitem[DX06]{DX06}
C.~Dong and F.~Xu,
\emph{Conformal nets associated with lattices and their orbifolds},
Adv. Math. \textbf{206} (2006), 279--306.

\bibitem[EGNO15]{EGNO15}
P.~Etingof, S.~Gelaki, D.~Nikshych and V.~Ostrik,
\emph{Tensor categories},
Mathematical Surveys and Monographs \textbf{205}, Amer. Math. Soc., Providence, RI, 2015.

\bibitem[FHL93]{FHL93}
I.~B.~Frenkel, Y.-Z.~Huang and J.~Lepowsky,
\emph{On axiomatic approaches to vertex operator algebras and modules},
Mem. Amer. Math. Soc. \textbf{104} (1993), no.~494.

\bibitem[FK80]{FK80}
I.~B.~Frenkel and V.~G.~Kac,
\emph{Basic representations of affine Lie algebras and dual resonance models},
Invent. Math. \textbf{62} (1980), 23--66.

\bibitem[FZ92]{FZ92}
I.~B.~Frenkel and Y.~Zhu,
\emph{Vertex operator algebras associated to representations of affine and Virasoro algebras},
Duke Math. J. \textbf{66} (1992), 123--168.

\bibitem[FGSV99]{FGSV99}
J.~Fuchs, A.~Ch.~Ganchev, K.~Szlach\'anyi and P.~Vecserny\'es,
\emph{$S_4$ symmetry of $6j$ symbols and Frobenius--Schur indicators in rigid monoidal $C^*$ categories},
J. Math. Phys. \textbf{40} (1999), 408--426.

\bibitem[GF93]{GF93}
F.~Gabbiani and J.~Fr\"ohlich,
\emph{Operator algebras and conformal field theory},
Comm. Math. Phys. \textbf{155} (1993), 569--640.

\bibitem[GL96]{GL96}
D.~Guido and R.~Longo,
\emph{The conformal spin and statistics theorem},
Comm. Math. Phys. \textbf{181} (1996), 11--35.

\bibitem[Gui21]{Gui21}
B.~Gui,
\emph{Bisognano--Wichmann property for rigid categorical extensions and non-local extensions of conformal nets},
Ann. Henri Poincar\'e \textbf{22} (2021), 4017--4062; arXiv:1912.10682.

\bibitem[Gui26]{Gui26}
B.~Gui,
\emph{Unbounded field operators in categorical extensions of conformal nets},
arXiv:2001.03095v5, 2026.

\bibitem[HT25]{HT25}
A.~G.~Henriques and J.~E.~Tener,
\emph{Every conformal net has an associated unitary VOA},
arXiv:2507.20735v3, 2025.

\bibitem[HT26]{HT26}
A.~G.~Henriques and J.~E.~Tener,
\emph{A genus zero functorial CFT associated to the vacuum sector of a conformal net},
arXiv:2608.24437, 2026.

\bibitem[Hua08]{Hua08}
Y.-Z.~Huang,
\emph{Rigidity and modularity of vertex tensor categories},
Commun. Contemp. Math. \textbf{10} (2008), suppl.~1, 871--911.

\bibitem[Kac90]{Kac90}
V.~G.~Kac,
\emph{Infinite-dimensional Lie algebras}, 3rd ed.,
Cambridge University Press, Cambridge, 1990.

\bibitem[Kac98]{Kac98}
V.~G.~Kac,
\emph{Vertex algebras for beginners}, 2nd ed.,
University Lecture Series \textbf{10}, Amer. Math. Soc., Providence, RI, 1998.

\bibitem[KLX05]{KLX05}
V.~G.~Kac, R.~Longo and F.~Xu,
\emph{Solitons in affine and permutation orbifolds},
Comm. Math. Phys. \textbf{253} (2005), 723--764.

\bibitem[Kaw15]{Kaw15}
Y.~Kawahigashi,
\emph{Conformal field theory, tensor categories and operator algebras},
J. Phys. A \textbf{48} (2015), 303001.

\bibitem[KL04]{KL04}
Y.~Kawahigashi and R.~Longo,
\emph{Classification of local conformal nets. Case $c<1$},
Ann. of Math. (2) \textbf{160} (2004), 493--522.

\bibitem[KL06]{KL06}
Y.~Kawahigashi and R.~Longo,
\emph{Local conformal nets arising from framed vertex operator algebras},
Adv. Math. \textbf{206} (2006), 729--751.

\bibitem[KLM01]{KLM01}
Y.~Kawahigashi, R.~Longo and M.~M\"uger,
\emph{Multi-interval subfactors and modularity of representations in conformal field theory},
Comm. Math. Phys. \textbf{219} (2001), 631--669.

\bibitem[LL04]{LL04}
J.~Lepowsky and H.~Li,
\emph{Introduction to vertex operator algebras and their representations},
Progress in Mathematics \textbf{227}, Birkh\"auser, Boston, 2004.

\bibitem[LR95]{LR95}
R.~Longo and K.-H.~Rehren,
\emph{Nets of subfactors},
Rev. Math. Phys. \textbf{7} (1995), 567--597.

\bibitem[LR97]{LR97}
R.~Longo and J.~E.~Roberts,
\emph{A theory of dimension},
K-Theory \textbf{11} (1997), 103--159.

\bibitem[LX04]{LX04}
R.~Longo and F.~Xu,
\emph{Topological sectors and a dichotomy in conformal field theory},
Comm. Math. Phys. \textbf{251} (2004), 321--364.

\bibitem[NS07a]{NS07a}
S.-H.~Ng and P.~Schauenburg,
\emph{Higher Frobenius--Schur indicators for pivotal categories},
in: Hopf algebras and generalizations, Contemp. Math. \textbf{441}, Amer. Math. Soc., Providence, RI, 2007, 63--90.

\bibitem[NS07b]{NS07b}
S.-H.~Ng and P.~Schauenburg,
\emph{Frobenius--Schur indicators and exponents of spherical categories},
Adv. Math. \textbf{211} (2007), 34--71.

\bibitem[RTT22]{RTT22}
C.~Raymond, Y.~Tanimoto and J.~E.~Tener,
\emph{Unitary vertex algebras and Wightman conformal field theories},
Comm. Math. Phys. \textbf{395} (2022), 299--330.

\bibitem[Xu00]{Xu00}
F.~Xu,
\emph{Algebraic orbifold conformal field theories},
Proc. Natl. Acad. Sci. USA \textbf{97} (2000), 14069--14073.

\bibitem[Zhu96]{Zhu96}
Y.~Zhu,
\emph{Modular invariance of characters of vertex operator algebras},
J. Amer. Math. Soc. \textbf{9} (1996), 237--302.

\end{thebibliography}
\end{document}